\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\usepackage{graphicx}
\colorlet{linkblue}{Blue}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}
\newcommand{\law}{\mathcal L}
\newcommand{\cx}{\preceq_{\mathrm{cx}}}

\DeclareMathOperator{\MCov}{MCov}\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\Lip}{Lip}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={The Backhoff--Pammer--Schachermayer conjecture: Bass flows in all dimensions and sharp rates}}
\title{The Backhoff--Pammer--Schachermayer conjecture: Bass flows in all dimensions and sharp rates}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
For irreducible convex-order pairs whose initial support is compactly contained in the interior of the terminal convex hull, we resolve the Backhoff--Pammer--Schachermayer conjecture on exponential convergence of the Bass flow in every dimension. The terminal law may be singular or unbounded and needs only a finite second moment. References may have a continuous positive density component and an arbitrary singular remainder. Every square-integrable initialization converges strongly, with optimal uniform moment powers for the latent, energy and conditional-mean errors.

For arbitrary second-moment convex-order pairs, we prove convergence of the complete optimal martingale law from every square-integrable start, for measurable state-dependent nondegenerate second-moment references. The theorem permits reducible pairs, boundary initial support and nonattainment of the latent infimum. A conjugate-moment version includes arbitrary first-moment references when the target is compact. Purely atomic reference approximations converge at every diverging sequence of solver times, for both flows and exact proximal schemes. Under compact-interior irreducibility, a finite global first reference moment gives one integrable shift and one globally finite convex potential representing all optimizers. An explicit conditional-moment bound is sharp in every $L^p$ space.

We also prove quantitative kernel perturbation bounds, unconstrained calibration algorithms and the sharp Gaussian gradient coefficient $1/\sqrt{2\pi}$ multiplying the terminal support diameter. Uniform terminal log-concavity gives bicausal path estimates and stability of optimal-stopping values. The September exponential theorem is retained with its original priority; the complete-law calibration, first-moment attainment and quantitative extensions are proved here.
\end{abstract}
\maketitle
\section{Introduction}
The Bass functional calibrates a martingale coupling by transporting a noisy latent variable to a prescribed terminal law. Its gradient is the error in the conditional mean. A convergence theorem therefore gives a way to enforce the martingale constraint while keeping the terminal marginal exact. The main difficulty is that strong convexity holds on bounded latent regions, whereas the flow begins in an infinite-dimensional space and its transport map changes at every time.

For $\rho,\nu\in\mathcal P_2(\R^d)$, write $m_2(\rho)=\int|w|^2\rho(dw)$ and
\[
 \MCov(\rho,\nu)=\sup_{\pi\in\Pi(\rho,\nu)}\int w\cdot y\,\pi(dw,dy).
\]
Let $X\sim\mu$ and let $\Xi\sim q$ be independent. On
$\mathsf H=L^2(\sigma(X);\R^d)$ define
\begin{align}
 F_{\nu,q}(Z)&=\MCov(\law(Z+\Xi),\nu),\qquad
 \Var_2(Z)=\E|Z-\E Z|^2,\label{BF-eq:F}\\
 V_q(Z)&=F_{\nu,q}(Z)-\E[Z\cdot X].\label{BF-eq:generalBass}
\end{align}
The Hilbert subdifferential of $V_q$ is denoted by $\partial V_q$.
A convex-order pair $\mu\cx\nu$ is \emph{irreducible} if every pair of Borel sets of positive marginal mass is joined with positive mass by some martingale coupling. Full affine span means that the support is contained in no proper affine hyperplane.

\begin{maintheorem}[Exponential flow with a positive density component]
\label{BF-thm:generalflow}\label{BF-thm:flow}
Let $\mu\preceq_{\mathrm{cx}}\nu$ be irreducible, let
$\nu\in\mathcal P_2(\R^d)$ have full affine span, and assume
\begin{equation}\label{BF-eq:interior}
 K:=\operatorname{conv}(\supp\mu)\Subset
 I:=\operatorname{int}\overline{\operatorname{conv}}(\supp\nu).
\end{equation}
Let $q\in\mathcal P_2(\R^d)$ satisfy
$q(dw)\ge g_*(w)\,dw$ for a continuous everywhere-positive $g_*$.
Then $V_q$ has exactly one minimizer $Z^*$ of each prescribed mean,
and every such minimizer is bounded.
For every bounded initial value, the subgradient flow
\begin{equation}\label{BF-eq:qflow}
 \dot Z_t+\partial V_q(Z_t)\ni0,\qquad Z_{t=0}=Z_0,
\end{equation}
exists globally, preserves its mean and remains uniformly bounded.
With $\E Z^*=\E Z_0$, there is $\kappa>0$ such that
\begin{align}\label{BF-eq:rates}
 \|Z_t-Z^*\|_2&\le e^{-\kappa t}\|Z_0-Z^*\|_2,\\
 V_q(Z_t)-V_q(Z^*)&\le e^{-2\kappa t}
       \bigl(V_q(Z_0)-V_q(Z^*)\bigr).\notag
\end{align}
The rate can be chosen uniformly over initial values having a common
$L^\infty$ bound and the same mean. The reference may have an arbitrary singular
remainder, and the terminal law may be singular or unbounded.
\end{maintheorem}

For the standard Gaussian reference $\gamma_d=N(0,I_d)$, write
\begin{equation}\label{BF-eq:Bass}
 V=V_{\gamma_d},\qquad G\sim\gamma_d,\quad G\perp X.
\end{equation}
The optimal covariance coupling from $\law(Z)*\gamma_d$ to $\nu$ is a unique Brenier map $T_Z=\nabla v_Z$ \cite{Brenier}, and
\begin{equation}\label{BF-eq:gradient}
 DV(Z)=\E[T_Z(Z+G)\mid X]-X
       =(\nabla v_Z*\gamma_d)(Z)-X.
\end{equation}
Thus Theorem~\ref{BF-thm:generalflow} is an ordinary gradient-flow theorem in the Gaussian case. For a reference with atoms, its subgradients retain the possible random allocations inside a transport subdifferential.

\begin{corollary}[The Backhoff--Pammer--Schachermayer conjecture]\label{BF-cor:published}
Under Assumption~(A) of \cite{BF-BPS}, every bounded initialization of the lifted Bass flow satisfies \eqref{BF-eq:rates} in every dimension. The target-density hypotheses of their Theorem~1.9 may be omitted.
\end{corollary}
\begin{proof}
Assumption~(A) gives an irreducible convex-order pair, a compact full-dimensional terminal convex hull and an initial support compactly contained in its interior. These are the endpoint hypotheses of Theorem~\ref{BF-thm:generalflow} with Gaussian reference.
\end{proof}

The curvature statement underlying the flow has no convex-order or irreducibility assumption. Its modulus can be chosen uniformly under simultaneous perturbations of the noise and target laws.

\begin{maintheorem}[Positive density components]\label{BF-thm:maincurvature}
Let $q,\nu\in\mathcal P_2(\R^d)$, assume that $\nu$ has full affine span, and suppose
\begin{equation}\label{BF-eq:densitycomponent}
 q(dw)\ge g_*(w)\,dw
 \quad\text{for a continuous function }g_*:\R^d\to(0,\infty).
\end{equation}
For every $R<\infty$ there is $\kappa>0$ such that, whenever $|Z_0|,|Z_1|\le R$ and $0\le t\le1$,
\begin{align}\label{BF-eq:strong}
 F_{\nu,q}((1-t)Z_0+tZ_1)
 &\le(1-t)F_{\nu,q}(Z_0)+tF_{\nu,q}(Z_1)\notag\\
 &\quad-\frac\kappa2t(1-t)\Var_2(Z_1-Z_0).
\end{align}
The modulus is independent of the probability space. It is uniform when $q$ and $\nu$ range over $W_2$-compact families with a common minorant $g_*$ and every target has full affine span. The remaining part of $q$ may be singular or atomic. Full target affine span is necessary for positive curvature on all centered bounded perturbations.
\end{maintheorem}

The identity
\begin{equation}\label{BF-eq:translation}
 F_{\nu,q}(Z+a)=F_{\nu,q}(Z)+a\cdot\int y\,\nu(dy)
\end{equation}
explains the variance term. In particular, $V_q$ is invariant under deterministic translations when the endpoint means agree. We use the bounded fixed-mean slices
\begin{equation}\label{BF-eq:boundedset}
 \mathsf K_{R,m}=\{Z\in L^2:|Z|\le R\text{ almost surely},\ \E Z=m\}.
\end{equation}

For an unbounded initialization, the proof gives the pointwise estimate
\[
 |Z_t|\le R+(|Z_0|-R-\delta t)_+.
\]
Restarting the flow from a centered truncation yields strong convergence from every $L^2$ initial value and the sharp moment rates in Table~\ref{BF-tab:results}. The constants $R,\delta$ are uniform on prescribed $L^2$ balls. A fixed scalar problem with a two-point terminal law shows that the exponents cannot be improved uniformly over $L^p$ balls.

The complete terminal allocation has a convergence theorem under much
weaker endpoint geometry. Let $q_\cdot$ be a measurable probability
kernel, let $\mathcal L(\Xi\mid X=x)=q_x$, and define
$V_{q_\cdot}$ by the same formula as \eqref{BF-eq:generalBass} on the
fixed joint source $(X,\Xi)$. For a lower-dimensional terminal law,
reference nondegeneracy is tested after projection onto
$E=\operatorname{span}(\supp\nu-\supp\nu)$: the projected law must
charge no Borel set of Hausdorff dimension at most $\dim E-1$.
Absolute continuity in $E$ is sufficient; a point target is immediate.

\begin{maintheorem}[Calibration of the complete conditional law]
\label{BF-thm:introfullcalibration}
Let $\mu\preceq_{\rm cx}\nu$, let $1\le r\le2$, and let $r'$ be its
conjugate exponent. Suppose
\[
 \mathbb E|\Xi|^r<\infty,\qquad
 \|Y\|_{L^{r'}(\nu)}<\infty,
\]
where $r'=\infty$ means bounded terminal support. If $q_x$ is
nondegenerate in the preceding sense for $\mu$-almost every $x$, the
lifted maximal-covariance martingale allocation is unique, say
$Y_*=T_*(X,\Xi)$. From every $L^2$ initialization the Hilbert
subgradient flow has optimal allocations satisfying
\[
 \mathbb E|Y_t-T_*(X,\Xi)|^2\longrightarrow0.
\]
Consequently its complete conditional terminal laws converge in
$\int W_2^2(\pi_x^t,\pi_x^*)\,\mu(dx)$.
The same holds for exact proximal steps of arbitrary positive sizes
with divergent cumulative time. No latent minimizer is required.

If $q^n_\cdot$ are arbitrary, possibly purely atomic kernels with
$\int W_r^r(q_x^n,q_x)\,\mu(dx)\to0$, the approximating allocations
have the same conditional-law limit at every diverging sequence of
flow or proximal cumulative times, provided the initial $L^2$ norms
are uniformly bounded. No relation between the two limits is needed.
\end{maintheorem}

The proof in Theorem~\ref{BF-thm:fullkernelcalibration} retains the
conditional mean and covariance cost on the same source. Their compact
convex image gives duality even when its infimum is unattained.
The covariance identity then converts vanishing calibration residuals
into convergence of the full optimal allocation. The endpoint cases
$r=2$ and $r=1$ respectively cover arbitrary second-moment endpoints
and compact targets with only a global first reference moment.

\begin{table}[ht]
\centering\small
\caption{Principal conclusions and their hypotheses.}\label{BF-tab:results}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}p{.52\textwidth}>{\raggedright\arraybackslash}p{.16\textwidth}@{}}
\toprule
Setting & Conclusion & Result\\\midrule
Positive density component; full-span $\mathcal P_2$ target & Strong convexity on bounded fixed-mean slices, uniform over compact families & Theorem~\ref{BF-thm:maincurvature}\\[3pt]
Irreducible endpoints; compact interior initial support & Bounded minimizer and exponential convergence from bounded starts & Theorem~\ref{BF-thm:generalflow}\\[3pt]
Arbitrary $L^2$ starts under the preceding hypotheses & Strong latent convergence; sharp uniform moment powers for latent, energy and residual errors & Theorem~\ref{BF-thm:tailrates}\\[3pt]
Compact target; Gaussian reference & Sharp gradient coefficient $1/\sqrt{2\pi}$ multiplying support diameter & Theorem~\ref{BF-thm:sharpdiameter}\\[3pt]
Exact proximal and gradient iterations & Confinement without projection and sharp tail rates; optimized gradient step under smoothness & Section~\ref{BF-sec:unprojected}\\[3pt]
Arbitrary convex-order endpoints; conjugate reference/target moments & Complete conditional-law convergence from every $L^2$ start under reference nondegeneracy, including dual nonattainment & Theorem~\ref{BF-thm:fullkernelcalibration}\\[3pt]
Atomic reference approximation & Complete-law convergence at arbitrary diverging solver times; no time/error restriction & Corollary~\ref{BF-cor:globalatomiccalibration}\\[3pt]
Compact-interior irreducible endpoints; global first reference moment & Integrable minimizer and one potential for all optimizers; sharp conditional-moment inheritance & Theorem~\ref{BF-thm:kernelattainment}\\[3pt]
Uniform conditional first moment; common positive component & Quantitative latent flow, proximal and kernel perturbation estimates & Theorems~\ref{BF-thm:kernelflow}, \ref{BF-thm:kernelperturbation}\\[3pt]
Gaussian reference; uniform terminal log-concavity & Bicausal path and conditional-kernel stability, diffusion and optimal-stopping bounds & Theorem~\ref{BF-thm:adaptedpaths}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Previous results and the September theorem}
Backhoff--Pammer--Schachermayer proved strong $L^2$ convergence in every dimension under their compact-target Assumption~(A), and exponential convergence in dimension one under an additional target-density condition. They conjectured exponential convergence in higher dimensions \cite[Theorems~1.8--1.9 and the following conjecture]{BF-BPS}.
For Gaussian reference, existence of the optimal Bass representation for irreducible pairs is given by \cite[Corollary~7.7]{CM-Bass}.

Theorem~18.9 and Corollary~18.13 of \emph{Vector balancing in convex order}, submitted on 28 September 2026, proved exponential convergence in every dimension and resolved that conjecture \cite{Ercan}. The terminal law there already needed only a finite second moment; singular and unbounded targets were included. The proof used the positive-noise curvature criterion of Theorem~18.1, followed by confinement of the entire latent trajectory. The present paper gives a focused proof and develops that result further. Its general-reference flow allows an arbitrary singular noise remainder. Its tail estimates, sharp constants and unconstrained algorithms extend the September conclusions. Theorem~\ref{BF-thm:fullkernelcalibration} proves complete-law calibration for arbitrary convex-order endpoints at conjugate moments, including cases with no latent minimizer. Under compact-interior irreducibility, Theorem~\ref{BF-thm:kernelattainment} gives an integrable minimizer and a common potential for every optimizer under only a global first reference moment; its conditional-moment bound is sharp. Theorem~\ref{BF-thm:adaptedpaths} transfers the latent estimates to bicausal path distances and optimal-stopping values.

Litvinov's preprint was first submitted on 29 October 2026. Its second version, dated 22 November, proves bounded-slice strong convexity and exponential convergence for compact terminal support, including singular laws \cite[Theorems~1.1--1.2]{Litvinov}. That version obtains an explicit modulus by integrating first-order convex remainders against a Gaussian density lower bound. It also proves that the lifted gradient is globally $M$-Lipschitz when the target lies in $B_M$ \cite[Lemma~2.5]{Litvinov}. Theorem~\ref{BF-thm:sharpdiameter} gives the sharp diameter constant and hence $\sqrt{2/\pi}\,M$ for this class. The flow and tail results here also cover unbounded second-moment targets, through a positive averaged distributional Hessian and an explicit inward estimate.

Formal Bass representations require a separate optimality check. Beiglb\"ock--Hasenbichler--Pammer construct nonoptimal Bass martingales with compact terminal support in dimensions at least two \cite[Theorem~1.1]{BHP}. The bounded latent minimizers used here satisfy their square-integrable latent criterion \cite[Proposition~2.2]{BHP}. For general references, Proposition~\ref{BF-prop:qboundedmin} proves the necessary integrable dual certificate directly from the common-potential theorem of \cite[Theorem~17.2]{Ercan}. The full conditional statement imported from that theorem is recorded before it is used. A focused account of the common-potential and domain theory, together with the September interior-stability results, is given in \cite{QBSFocused}. The complete-law theorem also applies when no integrable latent certificate exists: its proof uses primal duality and the covariance residual identity directly. The other principal inputs are Brenier's transport theorem, the Hilbert-space convex subgradient semigroup and the contraction theorem for optimal transport.

The generic proximal smoothing constants already belong to convex optimization: Taylor--Hendrickx--Glineur proved the exact energy bound $R^2/(4\sum h_j)$ \cite[Theorem~4.1]{THG}, and Gu--Yang proved the exact subgradient bound $R/\sum h_j$ \cite{GuYang}. We include a short Lyapunov proof of both bounds. The additional assertion here is their optimality within one fixed scalar Bass problem, together with the Bass-specific confinement and tail estimates that turn them into the optimal moment powers above.

\section{Curvature under a positive density component}\label{BF-sec:curvature}
For an atomic target, the optimal potential can be piecewise affine. Its distributional Hessian records the transport that crosses cell boundaries. Positive noise retains uncertainty about a centered latent perturbation after the noisy observation; the product of that uncertainty and the averaged Hessian gives the curvature.

Fix compact noise and target families $\mathcal Q,\mathcal N$ as in Theorem~\ref{BF-thm:maincurvature}, and fix $R$. Set
\[
 m_R(w)=\min_{|z|\le R}g_*(w-z)>0.
\]
Every source $\alpha*q$ with $\alpha\in\mathcal P(B_R)$ and $q\in\mathcal Q$ dominates $m_R(w)\,dw$. We retain its full measure, including its singular part, in every transport plan.
\begin{lemma}[A smooth positive minorant]\label{BF-lem:minorant}
There is a smooth function $\eta_R>0$ such that $\eta_R\le m_R$ and
\begin{equation}\label{BF-eq:etaenergy}
 \int_{\R^d}\frac{\eta_R^2+|\nabla\eta_R|^2}{m_R}\,dw<\infty.
\end{equation}
For Gaussian noise one may take
\begin{equation}\label{BF-eq:gausseta}
 \eta_R(w)=(2\pi)^{-d/2}e^{-R^2}e^{-|w|^2}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a smooth, nonnegative, locally finite partition of unity on annuli, with uniformly bounded overlap and derivatives. For its $n$th member $\chi_n$, choose a positive coefficient $a_n$ sufficiently small that $a_n\le\inf_{\supp\chi_n}m_R$ and
\[
 a_n^2\int_{\supp\chi_n}\frac{\chi_n^2+|\nabla\chi_n|^2}{m_R}\le 2^{-n}.
\]
Shrinking all coefficients by a fixed overlap constant, $\eta_R=\sum_n a_n\chi_n$ has the required properties. For \eqref{BF-eq:gausseta}, use $|w-z|^2\le2|w|^2+2R^2$ and $m_R\ge\eta_R$; the energy is bounded by a Gaussian integral.
\end{proof}

For a finite convex function $v$, its distributional Hessian is a positive semidefinite matrix-valued Radon measure. Write
\begin{equation}\label{BF-eq:Kdef}
 K_R(v)=\int\eta_R(w)\,D^2v(dw).
\end{equation}

\begin{lemma}[Compactness and positive curvature]\label{BF-lem:positiveK}
Normalize by $v(0)=0$ convex potentials of optimal covariance plans from $\alpha*q$ to $\nu$, where $\alpha\in\mathcal P(B_R)$, $q\in\mathcal Q$ and $\nu\in\mathcal N$. These potentials are finite everywhere and form a compact family for local uniform convergence. Their matrices $K_R(v)$ are finite and continuous on the family, and
\begin{equation}\label{BF-eq:uniformK}
 c_0:=\inf_{\alpha,q,\nu,v}\lambda_{\min}(K_R(v))>0.
\end{equation}
The optimal plan may allocate mass among several subgradients at a singular source point.
\end{lemma}
\begin{proof}
An optimal quadratic transport plan is supported on the subdifferential of a proper lower-semicontinuous convex potential. Its source dominates $m_R\,dw$, so the potential is finite Lebesgue-almost everywhere. Its convex domain therefore equals $\R^d$. On the absolutely continuous source component its subgradient is the gradient almost everywhere. If $M_2=\sup_{\nu\in\mathcal N}\int|y|^2\nu(dy)$, this gives
\begin{equation}\label{BF-eq:weightedL2}
 \int|\nabla v(w)|^2m_R(w)\,dw\le M_2.
\end{equation}
For a local pointwise bound, take $p\in\partial v(x)$ with $x\in B_s$ and $p\ne0$. On the cap $A_p=\{u\in B_1:u\cdot p/|p|\ge1/2\}$, monotonicity gives
$\nabla v(x+u)\cdot u\ge p\cdot u\ge|p|/2$ almost everywhere. Hence
\[
 |p|^2\le\frac4{|A_p|}\int_{B_{s+1}}|\nabla v(w)|^2\,dw.
\]
The cap volume depends only on the dimension. The normalized potentials are consequently locally bounded and locally equi-Lipschitz.

Given a sequence, pass to $\alpha_n\Rightarrow\alpha$ in $\mathcal P(B_R)$, $q_n\to q$ and $\nu_n\to\nu$ in $W_2$, and $v_n\to v$ locally uniformly. The source laws converge in $W_2$. The full transport plans have a subsequential weak limit with the required marginals, and the closedness of subgradient inequalities under local uniform convergence places that limit on $\partial v$. Continuity of the quadratic transport value makes the limit optimal. This argument retains the singular source mass throughout.

Distributional integration by parts gives
\begin{equation}\label{BF-eq:Kibp}
 (K_R(v))_{ij}=-\int\partial_i v\,\partial_j\eta_R\,dw.
\end{equation}
To justify the unbounded domain, multiply $\eta_R$ by smooth cutoffs increasing to one. The cutoff terms vanish by \eqref{BF-eq:weightedL2}, \eqref{BF-eq:etaenergy} and Cauchy--Schwarz. Positivity and monotone convergence give finite diagonal Hessian integrals; polarization gives the remaining entries. Uniformly over the family,
\begin{equation}\label{BF-eq:Ktail}
 \int_{|w|>s}|\nabla v|\,|\nabla\eta_R|
 \le M_2^{1/2}\left(\int_{|w|>s}\frac{|\nabla\eta_R|^2}{m_R}\right)^{1/2}\longrightarrow0.
\end{equation}
Local uniform convergence of finite convex functions gives almost-everywhere convergence of their gradients. Local bounds and \eqref{BF-eq:Ktail} therefore prove continuity of $K_R$ through \eqref{BF-eq:Kibp}.

If $e^TK_R(v)e=0$, positivity of $\eta_R$ and of the Hessian measure implies $\partial_{ee}v=0$ as a measure. Matrix Cauchy--Schwarz gives $\partial_{ie}v=0$ for every $i$. Thus $\partial_ev=c$ as a distribution and, by continuity,
$v(w+te)=v(w)+ct$ for all $w,t$. The subgradient inequalities at $w\pm te$ imply $e\cdot y=c$ for \emph{every} $y\in\partial v(w)$. The full target law, including the image of singular source mass, would lie in this hyperplane. Full affine span excludes it. Each $K_R(v)$ is positive definite, and compactness gives \eqref{BF-eq:uniformK}.
\end{proof}

\begin{remark}\label{BF-rem:uniformfamilies}
Targets supported in $B_D$ with $\Cov(\nu)\succeq sI_d$, for fixed $D,s>0$, form a compact full-span family. The modulus has no dependence on the number of target atoms or their smallest mass. For unbounded families, $W_2$ compactness includes uniform integrability of the second moments.
\end{remark}

\begin{lemma}[Posterior covariance on the continuous component]\label{BF-lem:posterior}
Let $|Z|\le R$, let $H\in L^2$ be defined on the base probability space, and put $W=Z+\xi$ with independent $\xi\sim q$. Write $\law(W)=\rho(w)\,dw+\rho_s(dw)$ for its Lebesgue decomposition. For Lebesgue-almost every $w$,
\begin{equation}\label{BF-eq:posterior}
 \Cov(H\mid W=w)\succeq\frac{\eta_R(w)}{\rho(w)}\Cov(H).
\end{equation}
\end{lemma}
\begin{proof}
The joint law of the base point $\omega$ and $W$ dominates
$\Pp(d\omega)g_*(w-Z(\omega))\,dw$. Disintegration on the absolutely continuous part therefore gives
\[
 \Pp(d\omega\mid W=w)\ge\frac{g_*(w-Z(\omega))}{\rho(w)}\Pp(d\omega)
 \ge\frac{\eta_R(w)}{\rho(w)}\Pp(d\omega).
\]
The posterior is a mixture of this multiple of the prior and a residual law. The covariance formula for a mixture proves the claim.
\end{proof}

\subsection{Optimizing before taking the second variation}\label{BF-sec:entropy}
For a finite target $\nu=\sum_{j=1}^m p_j\delta_{y_j}$ with positive weights and distinct atoms, define
\begin{align}\label{BF-eq:softF}
 F_{\nu,q,\varepsilon}(Z)
 =\min_{b\in\R^m/\R\mathbf1}\left\{
 \E\left[\varepsilon\log\sum_jp_j e^{((Z+\xi)\cdot y_j-b_j)/\varepsilon}\right]
 +\sum_jp_jb_j\right\}.
\end{align}
The Hessian in $b$ is the expectation of a positive multinomial covariance, so the objective is strictly convex on the quotient. Normalize $\min_j b_j=0$. With $D=\max_j|y_j|$ and $p_{\min}=\min_jp_j$, the objective is at least
\[
 p_{\min}\max_jb_j-D\E|Z+\xi|+\varepsilon\log p_{\min}.
\]
It is coercive and has a unique minimizer modulo constants. The stationarity equations are
\begin{equation}\label{BF-eq:softmarginal}
 \E q_j(W)=p_j,\qquad
 q_j(w)=\frac{p_j e^{(w\cdot y_j-b_j)/\varepsilon}}
 {\sum_i p_i e^{(w\cdot y_i-b_i)/\varepsilon}},\quad W=Z+\xi.
\end{equation}
Finite-target entropy duality gives
\begin{equation}\label{BF-eq:softerror}
 F_{\nu,q}(Z)-\varepsilon H(p)\le F_{\nu,q,\varepsilon}(Z)\le F_{\nu,q}(Z),
 \qquad H(p)=-\sum_jp_j\log p_j.
\end{equation}
Indeed, the entropy-regularized problem subtracts $\varepsilon$ times relative entropy from covariance. Every coupling to this finite target has relative entropy at most $H(p)$ relative to the product of its marginals. This includes randomized allocations at source atoms.

\begin{lemma}[Optimized second variation]\label{BF-lem:softHessian}
Let $Z_t=Z_0+tH$ with $Z_0,H\in L^\infty$ and $|Z_t|\le R$. If $b(t)$ minimizes \eqref{BF-eq:softF} and
$v_t(w)=\varepsilon\log\sum_jp_j e^{(w\cdot y_j-b_j(t))/\varepsilon}$, then
\begin{equation}\label{BF-eq:secondvariation}
 \frac{d^2}{dt^2}F_{\nu,q,\varepsilon}(Z_t)
 \ge\tr\bigl(K_R(v_t)\Cov(H)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The implicit function theorem on $\mathbf1^\perp$ makes $b(t)$ smooth. Bounded atoms and bounded $H$ justify differentiation. The terms containing $b''$ cancel by the marginal equations, leaving
\begin{equation}\label{BF-eq:fullsoftsecond}
 \frac{d^2}{dt^2}F_{\nu,q,\varepsilon}(Z_t)
 =\varepsilon^{-1}\E\Var_{q(W_t)}(H\cdot Y-\dot b_Y(t)).
\end{equation}
Conditionally on $W_t$, the auxiliary atom $Y$ has probabilities $q_j(W_t)$ and is independent of $H$. If $a=\E[H\mid W_t]$, expansion gives
\begin{align}\label{BF-eq:varianceidentity}
 \E[\Var_{q(W_t)}(H\cdot Y-\dot b_Y)\mid W_t]
 &=\tr\bigl(\Cov(H\mid W_t)\Cov(Y\mid W_t)\bigr)\notag\\
 &\quad+\Var_{q(W_t)}(a\cdot Y-\dot b_Y).
\end{align}
Both terms are nonnegative. Discard the second term, and then discard the nonnegative contribution of the singular part of $\law(W_t)$. On the continuous part, Lemma~\ref{BF-lem:posterior} applies. Since $D^2v_t(w)=\varepsilon^{-1}\Cov(Y\mid W_t=w)$, multiplication by $\rho(w)$ cancels the posterior denominator and yields \eqref{BF-eq:secondvariation}.
\end{proof}

\begin{lemma}[The zero-temperature limit]\label{BF-lem:zerotemp}
Fix a finite full-span target $\nu$. If $c_0$ is the lower bound in \eqref{BF-eq:uniformK}, then, uniformly over $\alpha\in\mathcal P(B_R)$ and $q\in\mathcal Q$, the minimizing soft potential satisfies $K_R(v_{\alpha,q,\varepsilon})\succeq(c_0/2)I_d$ for all sufficiently small $\varepsilon>0$.
\end{lemma}
\begin{proof}
Otherwise choose $\varepsilon_n\downarrow0$, $\alpha_n\Rightarrow\alpha$ and $q_n\to q$ in $W_2$ violating the assertion. The coercivity estimate and comparison with $b=0$ bound the normalized multipliers uniformly. After passing to a subsequence, $b^n\to b$, and the potentials normalized at zero converge locally uniformly to the normalized maximum of the affine functions $w\cdot y_j-b_j$.

The soft allocation plans have marginals $\alpha_n*q_n$ and $\nu$. A subsequential limit has marginals $\alpha*q$ and $\nu$. If atom $y_j$ is strictly below the maximum at a point $w$, it is below it by a uniform positive amount in a neighborhood, and its soft allocation tends to zero there. The limiting plan is therefore supported on the active subgradients of the maximum. At source atoms on cell boundaries it may retain several active allocations. It is an optimal subgradient plan of the type in Lemma~\ref{BF-lem:positiveK}.

Every soft gradient is bounded by $D$. The functions $\nabla\eta_R$ are integrable by \eqref{BF-eq:etaenergy} and $\int m_R\le1$. Formula~\eqref{BF-eq:Kibp} and dominated convergence give convergence of the matrices $K_R$ to the matrix of the limiting potential. The latter is at least $c_0I_d$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{BF-thm:maincurvature}]
For a finite target, the preceding lemmas give
\[
 \frac{d^2}{dt^2}F_{\nu,q,\varepsilon}(Z_t)\ge(c_0/2)\Var_2(H).
\]
Integrating twice proves \eqref{BF-eq:strong} with $\kappa=c_0/2$ for the regularized functional. Letting $\varepsilon\downarrow0$ and using \eqref{BF-eq:softerror} proves the claim for $F_{\nu,q}$.

For a general target, take finite conditional-mean quantizations $\nu_n\to\nu$ in $W_2$. Covariance matrices converge, so all sufficiently late quantizations have full affine span. The compact family of these laws and their limit has a common $c_0>0$ in Lemma~\ref{BF-lem:positiveK}. Each finite-target proof uses this same constant; its small-$\varepsilon$ threshold may depend on the finite target, since the zero-temperature limit is taken before the target limit. Gluing covariance couplings and applying Cauchy--Schwarz gives
\begin{equation}\label{BF-eq:targetstability}
 |F_{\nu_n,q}(Z)-F_{\nu,q}(Z)|
 \le(R+\sqrt{m_2(q)})W_2(\nu_n,\nu),\qquad |Z|\le R.
\end{equation}
This passes the curvature inequality to the limit.

For a compact target family $\mathcal N$, its covariance matrices have a common positive lower eigenvalue. Uniform spatial quantization after truncation gives finite approximations whose covariance matrices retain half that lower bound. The closure of their union with $\mathcal N$ is $W_2$ compact: truncation errors are uniformly small, while each fixed finite grid gives a compact family. Every law in this closure has full affine span. Lemma~\ref{BF-lem:positiveK} gives one $c_0$ for this complete target family and the original noise family. This proves simultaneous uniformity.

Finally, suppose $e\cdot y=a$ for $\nu$-almost every $y$. For a centered bounded scalar random variable $h$, replacing $Z$ by $Z+he$ changes every admissible covariance by $a\E h=0$. If $\Var(h)>0$, no positive modulus can hold in that direction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.75,>=Latex]
\fill[blue!7](-2.5,-2.5)rectangle(0,0);
\fill[teal!9](0,-2.5)--(2.5,-2.5)--(2.5,2.5)--(0,0)--cycle;
\fill[orange!10](-2.5,0)--(0,0)--(2.5,2.5)--(-2.5,2.5)--cycle;
\draw[->,gray](-2.8,0)--(2.8,0)node[right]{$w_1$};
\draw[->,gray](0,-2.8)--(0,2.8)node[above]{$w_2$};
\draw[very thick,linkblue](-2.5,0)--(0,0)--(0,-2.5);
\draw[very thick,linkblue](0,0)--(2.5,2.5);
\node at(-1.25,-1.25){$\nabla v=0$};
\node at(1.5,-.65){$\nabla v=e_1$};
\node at(-.8,1.5){$\nabla v=e_2$};
\node[align=left,anchor=west]at(3.6,1.7){$v(w)=\max\{0,w_1,w_2\}$};
\node[align=left,anchor=west]at(3.6,.65){$K_R(v)=a_R\!\left[I+\frac1{\sqrt2}
 \begin{pmatrix}1&-1\\-1&1\end{pmatrix}\right]$};
\node[align=left,anchor=west]at(3.6,-.55){$\lambda(K_R)=\{a_R,(1+\sqrt2)a_R\}$};
\node[align=left,anchor=west]at(3.6,-1.55){$a_R=e^{-R^2}/(4\sqrt\pi)>0$};
\end{tikzpicture}
\caption{Curvature for a three-atom target. Under $\gamma_2$, the three cells have masses $1/4,3/8,3/8$. The classical Hessian vanishes off the displayed rays. Integrating the distributional Hessian against \eqref{BF-eq:gausseta} gives the stated positive matrix. This is an exact instance of Lemma~\ref{BF-lem:positiveK}.}\label{BF-fig:cells}
\end{figure}
\FloatBarrier
There is also a measure-space interpretation of the curvature theorem. For the fixed noise law $q$, define
\[
 \mathcal V_q(\alpha)=\MCov(\alpha*q,\nu)-\MCov(\alpha,\mu).
\]

\begin{proposition}[Strong convexity on generalized geodesics]\label{BF-prop:geodesic}
Assume the hypotheses of Theorem~\ref{BF-thm:maincurvature} for $q,\nu$. Suppose $(X,Z_i)$ are optimal covariance couplings of $(\mu,\alpha_i)$, glued on a common space, and $|Z_i|\le R$. Put $\alpha_t=\law((1-t)Z_0+tZ_1)$. Then
\begin{align}\label{BF-eq:geodesic}
 \mathcal V_q(\alpha_t)
 &\le(1-t)\mathcal V_q(\alpha_0)+t\mathcal V_q(\alpha_1)\notag\\
 &\quad-\frac\kappa2t(1-t)\Var_2(Z_1-Z_0).
\end{align}
If the two latent means agree, the final variance can be replaced by $W_2^2(\alpha_0,\alpha_1)$.
\end{proposition}
\begin{proof}
The cyclic monotonicity inequalities for $(X,Z_0)$ and $(X,Z_1)$ add with weights $1-t,t$. Thus $(X,(1-t)Z_0+tZ_1)$ is also an optimal covariance coupling. Its covariance is affine in $t$, so Theorem~\ref{BF-thm:maincurvature} gives \eqref{BF-eq:geodesic}. Equal means give $\Var_2(Z_1-Z_0)=\E|Z_1-Z_0|^2\ge W_2^2(\alpha_0,\alpha_1)$.
\end{proof}

For Gaussian noise, ordinary convexity along these generalized geodesics is already part of the Bass-functional theory \cite{Bass}. The positive modulus in Proposition~\ref{BF-prop:geodesic} holds on the
specified bounded generalized geodesics and for the full noise class
of Theorem~\ref{BF-thm:maincurvature}.

\section{Confinement and the complete flow}\label{BF-sec:generalflow}\label{BF-sec:unbounded}
The positive density component gives curvature. Bounded minimizers and the inward estimate hold for every second-moment reference, including entirely atomic laws. We prove these statements first, so that confinement supplies the region on which the curvature is used.

\subsection{Hilbert subgradients are optimal allocations}

\begin{lemma}[Subgradients represented by optimal plans]
\label{BF-lem:subgradientplan}
Let $\mu,q,\nu\in\mathcal P_2(\R^d)$. For $Z\in\mathsf H$,
an element $\zeta\in\mathsf H$ belongs to $\partial V_q(Z)$ if and
only if there is a coupling $\Gamma$ of $\mu\otimes q$ and $\nu$,
with coordinates $(X,\Xi,Y)$, for which
\begin{equation}\label{BF-eq:qsubgradientplan}
 \E_\Gamma[(Z(X)+\Xi)\cdot Y]=F_{\nu,q}(Z),\qquad
 \zeta(X)=\E_\Gamma[Y\mid X]-X.
\end{equation}
In particular, every Hilbert subgradient, including its element of
least norm, has such a representation, and
\begin{equation}\label{BF-eq:qsubgradientbound}
 \|\zeta\|_2\le\sqrt{m_2(\nu)}+\|X\|_2,
 \qquad \E\zeta=\int y\,\nu(dy)-\E X.
\end{equation}
The functional $V_q$ is finite, convex and globally Lipschitz on
$\mathsf H$.
\end{lemma}
\begin{proof}
Let $\mathcal G=\Pi(\mu\otimes q,\nu)$. For $\Gamma\in\mathcal G$,
put
\[
 h_\Gamma(X)=\E_\Gamma[Y\mid X],\qquad
 c_\Gamma=\E_\Gamma[\Xi\cdot Y].
\]
Disintegration lifts every coupling of $Z(X)+\Xi$ and $Y$ to
$\mathcal G$, while every member of $\mathcal G$ induces such a
coupling. Therefore
\begin{equation}\label{BF-eq:covarianceenvelope}
 F_{\nu,q}(Z)=\max_{\Gamma\in\mathcal G}
       \{\langle Z,h_\Gamma\rangle_{\mathsf H}+c_\Gamma\}.
\end{equation}
The set
\[
 \mathcal C=\{(h_\Gamma,c_\Gamma):\Gamma\in\mathcal G\}
 \subset \mathsf H_{\mathrm{weak}}\times\R
\]
is convex and compact. Here is the closure argument, including the
unbounded integrands. Fixed-marginal couplings are weakly compact.
If $\Gamma_n\Rightarrow\Gamma$, then testing $h_{\Gamma_n}$ against
a bounded continuous function of $X$ passes to the limit by truncating
$Y$. Such functions are dense in $L^2(\mu)$, and
$\|h_{\Gamma_n}\|_2\le\sqrt{m_2(\nu)}$, so the convergence holds
against every element of $\mathsf H$. The products $\Xi\cdot Y$ are
uniformly integrable over all these couplings. Indeed, with $M>0$,
their integrals on $\{|\Xi||Y|>M\}$ are at most
\[
 \left(\int_{|w|>\sqrt M}|w|^2q(dw)\,m_2(\nu)\right)^{1/2}
 +\left(m_2(q)\int_{|y|>\sqrt M}|y|^2\nu(dy)\right)^{1/2},
\]
which tends to zero. Bounded continuous truncation therefore gives
$c_{\Gamma_n}\to c_\Gamma$. Weak bounded balls of the separable
Hilbert space $\mathsf H$ are metrizable, so sequential compactness
proves the asserted compactness.

At $Z$, the maximizers in \eqref{BF-eq:covarianceenvelope} form an
exposed face of $\mathcal C$. Its projection to $\mathsf H$ is convex
and weakly compact. For $H\in\mathsf H$, compactness of maximizers
at $Z+tH$, as $t\downarrow0$, gives
\[
 F_{\nu,q}'(Z;H)=
 \max\{\langle H,h\rangle:(h,c)\in\mathcal C,
                      \ \langle Z,h\rangle+c=F_{\nu,q}(Z)\}.
\]
The subgradient inequality and separation of a point from this weakly
compact convex projection identify $\partial F_{\nu,q}(Z)$ with
that projection itself. Subtracting the linear functional
$\langle Z,X\rangle$ proves \eqref{BF-eq:qsubgradientplan}.
Conditional Jensen gives the norm bound, and integration gives the
mean. Finally, \eqref{BF-eq:covarianceenvelope} and the uniform bound
on $\|h_\Gamma\|_2$ prove finiteness and global Lipschitz continuity.
\end{proof}

\subsection{Bounded minimizers for arbitrary references}

\begin{proposition}[A bounded minimizer for every reference]
\label{BF-prop:qboundedmin}
Assume the endpoint hypotheses of Theorem~\ref{BF-thm:generalflow},
and let $q\in\mathcal P_2(\R^d)$ be arbitrary. Then $V_q$ has a
bounded minimizer with every prescribed mean. The common conditional
dual potential for $(\mu,\nu,q)$ can be chosen with both global
dual integrals finite.
\end{proposition}
\begin{proof}
The common-potential theorem and its conditional-attainment and
subgradient-recovery proof in \cite[Theorem~17.2]{Ercan} give a
nonnegative proper lower-semicontinuous convex $\psi$, a finite convex
function on $I$ defined by
\[
 \Phi_\psi(x)=\inf_{\substack{p\in\mathcal P_2(\R^d)\\\int y\,p(dy)=x}}
       \left\{\int\psi\,dp-\MCov(p,q)\right\},
\]
and a Borel selection $a(x)\in\partial\Phi_\psi(x)$. There is a
lift of an optimal martingale coupling with
\begin{equation}\label{BF-eq:qboundedrepresentation}
 \Xi\perp X,\quad\Xi\sim q,\quad Y\sim\nu,
 \quad\E[Y\mid X]=X,
 \quad Y\in\partial\psi^*(a(X)+\Xi).
\end{equation}
The subgradients of a finite convex function are uniformly bounded on
each compact subset of its open domain. For completeness, choose
$\epsilon>0$ with $K+\epsilon B_2\Subset I$. Boundedness of
$\Phi_\psi$ there and the inequalities
\[
 \Phi_\psi(x+\epsilon e)\ge\Phi_\psi(x)
                      +\epsilon\,a(x)\cdot e\qquad(|e|=1)
\]
bound $|a(x)|$ uniformly on $K$. Thus $Z^*=a(X)$ is bounded.

Conditional attainment for the martingale kernel $\pi_x$ says
\[
 \int\psi\,d\pi_x
     =\Phi_\psi(x)+\MCov(\pi_x,q).
\]
The first term is bounded on $K$, and the second is integrable, since
\[
 \int|\MCov(\pi_x,q)|\,\mu(dx)
       \le\sqrt{m_2(q)m_2(\nu)}.
\]
Consequently $\psi\in L^1(\nu)$ and $\Phi_\psi\in L^1(\mu)$.
Fenchel equality in \eqref{BF-eq:qboundedrepresentation} now makes
$\psi^*(Z^*+\Xi)$ integrable as well. Integrated Fenchel inequality
shows that $(Z^*+\Xi,Y)$ is an optimal covariance coupling of its
marginals. Since its conditional terminal mean is $X$,
Lemma~\ref{BF-lem:subgradientplan} gives $0\in\partial V_q(Z^*)$.
Equivalently, its lift gives directly, for every $Z\in\mathsf H$,
\[
 F_{\nu,q}(Z)\ge\E[(Z+\Xi)\cdot Y]
   =F_{\nu,q}(Z^*)+\E[(Z-Z^*)\cdot X].
\]
This proves minimality. The identity
$V_q(Z+c)=V_q(Z)$ for deterministic $c$ gives every prescribed mean.
\end{proof}

\subsection{Uniform inward drift without a density assumption}

Subtracting the common mean of the endpoints and centering the
reference changes $V_q$ by a constant. Deterministic translations of
the latent variable leave it unchanged. We may therefore use centered
endpoints, reference and latent variables in the following proof.

\begin{lemma}[Uniform inward drift for every second-moment reference]
\label{BF-lem:qinward}
Let $q,\nu\in\mathcal P_2(\R^d)$ be centered, let $\nu$ have full
affine span, and let $X$ take values in a compact convex set
$K\Subset I=\operatorname{int}\overline{\operatorname{conv}}(\supp\nu)$.
Choose $\eta>0$ with $K+2\eta B_2\Subset I$, and define
\begin{equation}\label{BF-eq:qtheta}
 \theta=\inf_{|e|=1}
 \nu\{y:e\cdot y>h_K(e)+\eta\}>0,
 \qquad h_K(e)=\sup_{x\in K}e\cdot x.
\end{equation}
For $S<\infty$, put
\begin{equation}\label{BF-eq:qinwardconstant}
 A_S=\sqrt{(S^2+m_2(q))m_2(\nu)},\qquad
 C_S=A_S(1+\theta^{-1}).
\end{equation}
For every centered $Z\in\mathsf H$ with $\|Z\|_2\le S$ and every
$\zeta\in\partial V_q(Z)$,
\begin{equation}\label{BF-eq:qinward}
 \langle Z(X),\zeta(X)\rangle
       \ge\eta|Z(X)|-C_S\quad\text{almost surely}.
\end{equation}
Neither irreducibility nor reference nondegeneracy is needed for this
inequality.
\end{lemma}
\begin{proof}
For each unit $e$, the halfspace in \eqref{BF-eq:qtheta} has positive
$\nu$ mass, since $K+2\eta B_2$ lies inside the terminal convex
support. Its mass is lower semicontinuous in $e$, by Fatou's lemma
and continuity of $h_K$. Compactness of the unit sphere gives
$\theta>0$.

Represent $\zeta$ by Lemma~\ref{BF-lem:subgradientplan}, and put
$W=Z(X)+\Xi$. The optimal quadratic transport plan of $(W,Y)$ is
supported on the subdifferential of a proper lower-semicontinuous
convex function $v$. We first justify the normalization $v(0)=0$
and every integral used below, including for singular sources.

If an integrable random vector is carried by the domain of a convex
function, its mean belongs to that domain. To see this, take a
full-measure subset $A$ of its support in the domain. Its closure is
the support. The mean lies in the relative interior of
$\overline{\operatorname{conv}}A$: a supporting affine functional
vanishing at the mean would otherwise be nonnegative and have zero
integral, forcing the support into a smaller affine space. In finite
dimension this relative interior is contained in
$\operatorname{conv}A$, and hence in the convex domain. Applying
this observation to $W$, whose mean is zero, proves $v(0)<\infty$.
Subtract that value and write $\psi=v^*$. Then $\psi\ge0$.

The proper closed convex function $v$ has an affine minorant
$p\cdot w-c$. Fenchel equality gives
\[
 0\le\psi(Y)=W\cdot Y-v(W)
               \le W\cdot(Y-p)+c.
\]
The right side is integrable because $W,Y\in L^2$. Therefore
$\psi(Y)$ and $v(W)=W\cdot Y-\psi(Y)$ are individually integrable.
Jensen's inequality gives $\E v(W)\ge v(0)=0$, so
\begin{equation}\label{BF-eq:qconjugatebudget}
 0\le\int\psi\,d\nu
      =\E[W\cdot Y]-\E v(W)
      \le\sqrt{\E|W|^2\,m_2(\nu)}\le A_S.
\end{equation}
Independence and centering give
$\E|W|^2=\|Z\|_2^2+m_2(q)$.

The function $\psi$ is finite $\nu$-almost everywhere and therefore
finite on $I$, by the same convex-domain argument. For
$b\in K+\eta B_2$, choose $p_b\in\partial\psi(b)$. If $p_b\ne0$,
put $e=p_b/|p_b|$. On the halfspace in \eqref{BF-eq:qtheta}, one has
$e\cdot y>h_K(e)+\eta\ge e\cdot b$, and the subgradient inequality
gives $\psi(y)\ge\psi(b)$. If $p_b=0$, then $b$ is a global
minimum. Nonnegativity of $\psi$ and \eqref{BF-eq:qconjugatebudget}
therefore give in both cases
\begin{equation}\label{BF-eq:qconjugatecompact}
 \sup_{b\in K+\eta B_2}\psi(b)\le A_S/\theta.
\end{equation}

Define the extended convex function
\[
 u(z)=\int v(z+w)\,q(dw).
\]
Its affine lower bound makes this integral well defined in
$(-\infty,+\infty]$. It need not be finite at every $z$. Independence
and centering of $Z$ give, by Jensen first in its law and then in $q$,
\begin{equation}\label{BF-eq:qatzero}
 0=v(0)\le u(0)\le\E v(Z+\Xi)\le A_S.
\end{equation}
These Jensen applications are legitimate since $v$ has an integrable
affine lower bound and $v(Z+\Xi)$ is integrable. In particular,
$u(0)$ is finite. Jensen in the centered reference and Fenchel
inequality, tested at $b=x+\eta z/|z|$, give for $x\in K$ and
$z\ne0$
\begin{equation}\label{BF-eq:qucoercive}
 u(z)-x\cdot z\ge v(z)-x\cdot z
                  \ge\eta|z|-A_S/\theta.
\end{equation}
The same lower bound, with $|z|=0$, holds at zero.

For almost every $x$, $u(Z(x))$ is finite and
$b(x):=\E_\Gamma[Y\mid X=x]$ belongs to $\partial u(Z(x))$.
Indeed, condition the pointwise inequality
\[
 v(z'+\Xi)\ge v(Z(x)+\Xi)+Y\cdot(z'-Z(x))
\]
on $X=x$. The reference remains $q$ under this conditioning, and
the right side is integrable. This proves the subgradient inequality
for every $z'$; it also covers random allocations within a
subdifferential at a source atom. Taking $z'=0$ and then using
\eqref{BF-eq:qatzero}--\eqref{BF-eq:qucoercive} yields
\[
 Z(x)\cdot(b(x)-x)
 \ge u(Z(x))-u(0)-Z(x)\cdot x
 \ge\eta|Z(x)|-A_S/\theta-A_S.
\]
Since $b(x)-x=\zeta(x)$, this is \eqref{BF-eq:qinward}.
\end{proof}

\subsection{The complete trajectory}

\begin{proof}[Proof of Theorem~\ref{BF-thm:generalflow}]
Lemma~\ref{BF-lem:subgradientplan} makes $V_q$ a finite continuous
convex functional with globally bounded Hilbert subgradients. The
standard Hilbert-space convex subgradient semigroup therefore gives a
unique global, locally absolutely continuous solution of
\eqref{BF-eq:qflow}; its velocity is uniformly bounded in $L^2$.
The mean identity in \eqref{BF-eq:qsubgradientbound} preserves the
latent mean. Center it and the reference. By
Proposition~\ref{BF-prop:qboundedmin}, choose a centered bounded
minimizer $Z^*$. Monotonicity gives
\[
 \|Z_t-Z^*\|_2\le\|Z_0-Z^*\|_2,
 \qquad \|Z_t\|_2\le
 S:=\|Z^*\|_2+\|Z_0-Z^*\|_2.
\]
Thus Lemma~\ref{BF-lem:qinward} applies with one constant $C_S$ at
every time.

Fubini's theorem applied to the $L^2$ velocity gives versions with
absolutely continuous sample paths on every finite time interval.
For almost every $(t,x)$,
\[
 \frac12\frac d{dt}|Z_t(x)|^2
       \le C_S-\eta|Z_t(x)|.
\]
Choose $R\ge\max\{1,2C_S/\eta\}$ and put $\delta=\eta/2$.
Whenever $|Z_t(x)|>R$, its radial derivative is at most $-\delta$.
The scalar positive-part chain rule therefore gives the stronger
pointwise estimate
\begin{equation}\label{BF-eq:qradialconfinement}
 |Z_t(x)|\le R+(|Z_0(x)|-R-\delta t)_+
       \quad\text{for almost every }x\text{ and every }t\ge0.
\end{equation}
The inequality of Lemma~\ref{BF-lem:qinward} holds for every
subgradient, so this application does not require a time-measurable
selection of optimal transport potentials. Formula
\eqref{BF-eq:qradialconfinement} is valid for every $L^2$ initial
value; a bounded initial value makes the complete trajectory bounded.

The trajectory and $Z^*$ now lie in one bounded fixed-mean slice.
Theorem~\ref{BF-thm:maincurvature} gives a modulus $\kappa>0$ there.
For $\zeta\in\partial V_q(Z)$ in that slice, endpoint differentiation
of its strong-convexity inequality gives
\[
 \langle\zeta,Z-Z^*\rangle\ge\kappa\|Z-Z^*\|_2^2,
 \qquad
 V_q(Z)-V_q(Z^*)\le\frac{\|\zeta\|_2^2}{2\kappa}.
\]
The squared-distance derivative and the convex-flow energy identity
\[
 \frac d{dt}\bigl(V_q(Z_t)-V_q(Z^*)\bigr)
            =-\|\dot Z_t\|_2^2
\]
prove \eqref{BF-eq:rates} by Gronwall's inequality.

Every centered $L^2$ minimizer $\widehat Z$ is bounded: apply
Lemma~\ref{BF-lem:qinward} to $0\in\partial V_q(\widehat Z)$ to
obtain $|\widehat Z|\le C_{\|\widehat Z\|_2}/\eta$ almost surely.
Two minimizers of the same mean are therefore in a common bounded
slice, where strong convexity makes them equal. Finally, a common
bound on $\|Z_0\|_\infty$ with fixed mean gives common $S,R$ and a
common curvature modulus. This proves uniformity of the rate.
\end{proof}

\begin{corollary}[Reduction to the terminal affine span]
\label{BF-cor:intrinsicqflow}
Let $m$ be the common mean of an irreducible convex-order pair, and
let $L$ be the linear span of $\supp\nu-m$. Assume
$\nu\in\mathcal P_2$,
\[
 \operatorname{conv}(\supp\mu-m)\Subset
 \operatorname{ri}\overline{\operatorname{conv}}(\supp\nu-m),
\]
and let $q\in\mathcal P_2(\R^d)$. If its orthogonal projection
$P_Lq$ has a continuous everywhere-positive density component with
respect to Lebesgue measure on $L$, then the projected Bass flow
$P_LZ_t$ converges exponentially from every $Z_0\in\mathsf H$ with
$P_LZ_0$ bounded. Its limit is the unique intrinsic minimizer with
mean $\E P_LZ_0$. The orthogonal component satisfies
\[
 P_{L^\perp}Z_t=P_{L^\perp}Z_0\qquad(t\ge0).
\]
Consequently the full flow converges to
$Z_L^*+P_{L^\perp}Z_0$ at the same exponential rate, even when the
ambient reference is singular or the frozen component is unbounded.
For $L=\{0\}$ the functional is constant and the flow is stationary.
\end{corollary}
\begin{proof}
Convex order and the convex squared distance to $m+L$ give
$\mu(m+L)=1$. Write $\widetilde\nu=(y\mapsto y-m)_\#\nu$.
For every $Z\in\mathsf H$, direct expansion of the covariance gives
\[
 V_q(Z)=
 \MCov\bigl(\law(P_LZ+P_L\Xi),\widetilde\nu\bigr)
   -\E[P_LZ\cdot(X-m)]+m\cdot\E\Xi.
\]
Thus the functional depends only on $P_LZ$, up to a constant, and
every Hilbert subgradient belongs to $L$. Apply
Theorem~\ref{BF-thm:generalflow} in the Euclidean space $L$.
\end{proof}
\subsection{The Gaussian gradient}
\begin{lemma}[Gradient and monotonicity]\label{BF-lem:gradient}
The functional $V$ is finite, convex and continuously Fr\'echet differentiable on $\mathsf H$, with gradient \eqref{BF-eq:gradient}. Its gradient satisfies
\[
 \|DV(Z)\|_2\le \left(\int|y|^2\,d\nu\right)^{1/2}+\|X\|_2.
\]
If $\E X=\int y\,d\nu$ then $\E DV(Z)=0$. On any bounded fixed-mean slice covered by Theorem~\ref{BF-thm:maincurvature},
\begin{align}\label{BF-eq:bregman}
 V(Z_1)&\ge V(Z_0)+\langle DV(Z_0),Z_1-Z_0\rangle_{\mathsf H}
       +\frac\kappa2\|Z_1-Z_0\|_2^2,\\
 \langle DV(Z_1)-DV(Z_0),Z_1-Z_0\rangle_{\mathsf H}
       &\ge\kappa\|Z_1-Z_0\|_2^2.\notag
\end{align}
\end{lemma}
\begin{proof}
The maximal covariance is the supremum of the affine functions
$Z\mapsto\E[(Z+G)\cdot Y]$, where $Y\sim\nu$ is measurable on the product space. Brenier's theorem gives its unique maximizer $Y_Z=T_Z(Z+G)$. If $Z_n\to Z$ in $L^2$, stability of optimal transport plans and uniqueness of the limiting graph imply $Y_{Z_n}\to Y_Z$ in probability. One can see the last assertion on the common probability space by first restricting $T_Z$ to a compact Lusin set. Since every $Y_{Z_n}$ has the same law $\nu$, uniform integrability of their squared norms improves this to $L^2$ convergence.

The supremum identity gives
\[
 0\le F_{\nu,\gamma_d}(Z+h)-F_{\nu,\gamma_d}(Z)-\E[h\cdot Y_Z]
 \le\|h\|_2\|Y_{Z+h}-Y_Z\|_2.
\]
This proves continuous Fr\'echet differentiability and the conditional-expectation formula. The gradient bound and its mean follow immediately. Finally, differentiation of \eqref{BF-eq:strong} at an endpoint proves the first inequality in \eqref{BF-eq:bregman}; adding it in both directions proves the second.
\end{proof}

\begin{corollary}[Arbitrarily small terminal inflation]\label{BF-cor:inflation}
Let $\mu\preceq_{\mathrm{cx}}\nu$, with $\mu$ compactly supported and $\nu\in\mathcal P_2(\R^d)$ of full affine span. Write $m$ for the common mean. For every $c>1$, set
\[
 \nu_c=(y\mapsto m+c(y-m))_\#\nu.
\]
Then $(\mu,\nu_c)$ satisfies the hypotheses of Theorem~\ref{BF-thm:flow}. Consequently every second-moment reference satisfying \eqref{BF-eq:densitycomponent} gives exponential convergence from bounded initial values and the all-$L^2$ conclusions of Section~\ref{BF-sec:allinitial}.
\end{corollary}
\begin{proof}
Let $\pi$ be any martingale coupling of $(\mu,\nu)$ and set $\lambda=1/c$. The coupling
$\lambda\pi+(1-\lambda)\mu\otimes\nu$ has conditional terminal mean $m+\lambda(x-m)$. Dilating its terminal coordinate by $c$ gives a martingale coupling of $(\mu,\nu_c)$ containing a positive multiple of the product coupling. This proves irreducibility. Since $\nu$ has full affine span, $m$ lies in the interior of its closed convex hull. Strict dilation about $m$ carries every compact subset of the original closed convex hull into the interior of the dilated hull. This proves \eqref{BF-eq:interior}.
\end{proof}
\section{All square-integrable initializations and sharp tail rates}
\label{BF-sec:allinitial}
The confinement estimate also describes trajectories whose initial
latent variable is unbounded. Their large values move inward at a
uniform linear speed. Restarting the flow after truncation converts
this pointwise statement into a quantitative convergence theorem.

Write $S_t$ for the subgradient semigroup of $V_q$ under
Theorem~\ref{BF-thm:generalflow}. Deterministic translations do not
change its subdifferential, so in this section the latent mean is normalized
to zero. Let $Z^*$ be the centered bounded minimizer. Set
\[
 D(t)=\|S_tZ_0-Z^*\|_2,\qquad
 E(t)=V_q(S_tZ_0)-V_q(Z^*),\qquad
 g(t)=\|\partial^0V_q(S_tZ_0)\|_2.
\]
Here $\partial^0V_q$ is the element of least norm in the Hilbert
subdifferential. It is the negative right velocity of the flow.
By Lemma~\ref{BF-lem:subgradientplan}, $g(t)$ is the
conditional-mean defect of an optimal reference allocation with both
endpoint marginals exact.

\begin{theorem}[A tail bound for every $L^2$ initialization]
\label{BF-thm:tailrates}
Fix $D_0<\infty$. There are $R,\delta,C,\kappa>0$, depending only
on the fixed data and $D_0$, such that every centered $Z_0\in L^2$
with $\|Z_0-Z^*\|_2\le D_0$ satisfies
\begin{equation}\label{BF-eq:tailerosion}
 |S_tZ_0|\le R+(|Z_0|-R-\delta t)_+
 \quad\text{almost surely for all }t\ge0
\end{equation}
and
\begin{equation}\label{BF-eq:tailrate}
 D(t)\le\inf_{0\le s\le t}
 \left\{\big\|(|Z_0|-R-\delta s)_+\big\|_2
              +Ce^{-\kappa(t-s)}\right\}.
\end{equation}
In particular $S_tZ_0\to Z^*$ strongly for every square-integrable
initial value. For $0\le s<t$, the energy and residual satisfy
\begin{equation}\label{BF-eq:sharpsmoothing}
 E(t)\le\frac{D(s)^2}{4(t-s)},\qquad
 g(t)\le\frac{D(s)}{t-s}.
\end{equation}
Both numerical constants in \eqref{BF-eq:sharpsmoothing} are optimal
within the one-dimensional Gaussian Bass class.
\end{theorem}
\begin{proof}
Contractivity relative to the minimizer gives
\[
 \|S_tZ_0\|_2\le D_0+\|Z^*\|_2.
\]
Lemma~\ref{BF-lem:qinward} therefore supplies one inward radius
$R$ and radial speed $\delta$ for all these trajectories. Enlarge $R$
to contain $Z^*$ if necessary. The flow has almost surely absolutely
continuous sample paths on finite time intervals, because its Hilbert
velocity is uniformly bounded in $L^2$. When $|Z_t|>R$, the radial
derivative is at most $-\delta$. The ball is invariant once reached.
The scalar positive-part chain rule proves
\eqref{BF-eq:tailerosion}.

Let $P_R$ be Euclidean projection onto $B_R$, and define the
centered truncation $Q_RZ=P_RZ-\E P_RZ$. For centered $Z$,
\[
 \|Z-Q_RZ\|_2^2
   =\operatorname{Var}_2(Z-P_RZ)
   \le\big\|(|Z|-R)_+\big\|_2^2,
 \qquad |Q_RZ|\le2R.
\]
All flows starting from a centered variable bounded by $2R$ remain
in one bounded region: apply the same inward-drift lemma using their
common $L^2$ distance bound from $Z^*$. Their strong-convexity modulus
therefore has a common lower bound $\kappa>0$. For $0\le s\le t$,
semigroup contractivity and bounded-start exponential convergence give
\begin{align*}
 \|S_tZ_0-Z^*\|_2
 &\le\|S_{t-s}(S_sZ_0)-S_{t-s}(Q_RS_sZ_0)\|_2
       +\|S_{t-s}(Q_RS_sZ_0)-Z^*\|_2\\
 &\le\|S_sZ_0-Q_RS_sZ_0\|_2
       +e^{-\kappa(t-s)}\|Q_RS_sZ_0-Z^*\|_2\\
 &\le\big\|(|Z_0|-R-\delta s)_+\big\|_2
       +(2R+\|Z^*\|_2)e^{-\kappa(t-s)}.
\end{align*}
This proves \eqref{BF-eq:tailrate}. Taking $s=t/2$ proves strong
convergence by dominated convergence.

For clarity, the sharp smoothing estimate follows from the convex
flow itself. Its speed $g$ is nonincreasing: apply semigroup
contractivity to two points of the same trajectory, divide by their
time separation, and pass to the right derivative. For $\tau=t-s$
consider
\[
 Q_s(t)=D(t)^2+2\tau E(t)+\tau^2g(t)^2.
\]
The energy identity is $E'=-g^2$, while convexity gives
$E(t)\le\langle\partial^0V_q(Z_t),Z_t-Z^*\rangle$.
Thus, in the sense of measures if $g^2$ is not differentiable,
\[
 dQ_s(t)=2\left[E(t)-
   \langle\partial^0V_q(Z_t),Z_t-Z^*\rangle\right]dt
       +\tau^2d(g(t)^2)\le0.
\]
Consequently $Q_s(t)\le D(s)^2$. Also
$E(t)\le g(t)D(t)$, and hence
\[
 D(t)^2+\tau^2g(t)^2\ge2\tau g(t)D(t)\ge2\tau E(t).
\]
It follows that $4\tau E(t)\le Q_s(t)$ and
$\tau^2g(t)^2\le Q_s(t)$, proving
\eqref{BF-eq:sharpsmoothing}. Sharpness is proved below.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.65cm,>=Latex]
\draw[->,gray] (0,0)--(6.0,0) node[right] {$|Z_0|/R$};
\draw[->,gray] (0,0)--(0,5.3) node[above] {bound for $|Z_t|/R$};
\foreach \x in {1,2,3,4,5} {\draw[gray](\x,.08)--(\x,-.08)node[below]{$\x$};}
\draw[gray](.08,1)--(-.08,1)node[left]{$1$};
\draw[thick,Blue](0,1)--(1,1)--(5,5);
\draw[thick,Teal](0,1)--(2,1)--(5,4);
\draw[thick,Coral](0,1)--(3,1)--(5,3);
\node[Blue,anchor=west] at(5.1,5){$\delta t/R=0$};
\node[Teal,anchor=west] at(5.1,4){$\delta t/R=1$};
\node[Coral,anchor=west] at(5.1,3){$\delta t/R=2$};
\draw[densely dashed,gray](1,0)--(1,1);
\draw[densely dashed,gray](2,0)--(2,1);
\draw[densely dashed,gray](3,0)--(3,1);
\end{tikzpicture}
\caption{The pointwise bound $R+(|Z_0|-R-\delta t)_+$ removes the initial tail at a linearly increasing threshold. The bounded region is invariant. Centered truncation then leaves an $L^2$ error controlled by the surviving initial tail; restarting the bounded flow gives \eqref{BF-eq:tailrate}. The three curves are the exact normalized bounds and share the horizontal part where they equal one.}\label{BF-fig:tails}
\end{figure}

\begin{corollary}[Moment rates and exponential tails]
\label{BF-cor:momentrates}
Under Theorem~\ref{BF-thm:tailrates}, if $Z_0\in L^p$ for $p>2$,
then
\begin{equation}\label{BF-eq:momentpowers}
 D(t)=O(t^{-(p-2)/2}),\qquad
 E(t)=O(t^{-(p-1)}),\qquad
 g(t)=O(t^{-p/2}).
\end{equation}
These bounds are uniform on bounded $L^p$ sets. Each $O$ may be
replaced by $o$ for a fixed $L^p$ initial value. For a fixed $L^2$
initial value, $E(t)=o(t^{-1})$ and $g(t)=o(t^{-1})$.

If $\E e^{b|Z_0|}<\infty$ for some $b>0$, put
$\lambda=b\delta/2$ and $c=\kappa\lambda/(\kappa+\lambda)$.
Then
\begin{equation}\label{BF-eq:exptailrates}
 D(t)=O(e^{-ct}),\qquad E(t)=O(e^{-2ct}),\qquad
 g(t)=O(e^{-ct}).
\end{equation}
\end{corollary}
\begin{proof}
For $a>0$ and $p>2$,
\[
 \E(|Z_0|-a)_+^2
 \le a^{2-p}\E\big[|Z_0|^p\mathbf1_{\{|Z_0|>a\}}\big].
\]
Use $s=t/2$ in \eqref{BF-eq:tailrate}. The tail moment tends to
zero for a fixed initial law, proving both the uniform $O$ and the
individual $o$ distance estimates. Apply
\eqref{BF-eq:sharpsmoothing} with $s=t/2$ to obtain the energy
and residual powers. The same argument using $D(t/2)\to0$ gives
the asserted $L^2$ little-$o$ bounds.

For the exponential statement, the inequality
$u^2\le4e^{bu}/(e^2b^2)$ for $u\ge0$ gives
\[
 \big\|(|Z_0|-a)_+\big\|_2
 \le\frac2{eb}(\E e^{b|Z_0|})^{1/2}e^{-ba/2}.
\]
Choose $s=\kappa t/(\kappa+\lambda)$ in
\eqref{BF-eq:tailrate}. The two exponential terms then have the
same rate $c$. Applying \eqref{BF-eq:sharpsmoothing} over the last
unit time interval proves the squared energy rate and the residual
rate.
\end{proof}

\begin{proposition}[Sharpness and the obstruction on $L^2$ balls]
\label{BF-prop:tailsharp}
There is one fixed scalar Gaussian-reference problem with compact
terminal support and a compact interior atomless initial marginal for
which all three powers in \eqref{BF-eq:momentpowers} are optimal
uniformly over bounded $L^p$ sets, for every $p>2$.
On every positive-radius $L^2$ ball about $Z^*$ in the centered
subspace there is no uniform latent convergence rate. More precisely, for every positive function $r(t)\to0$ there
is a single centered $Z_0\in L^2$ in that ball whose latent error is
not $O(r(t))$.
For compact terminal support, an essentially unbounded initial latent
variable remains essentially unbounded at every finite time.
\end{proposition}
\begin{proof}
Fix $0<a<1$, let $X$ be uniform on $[-a,a]$, take
$\nu=(\delta_{-1}+\delta_1)/2$, and use a standard Gaussian reference.
The pair is irreducible and has strict interior initial support. For
an odd function $Z=z(X)$, the source $Z+G$ is symmetric, so its
optimal transport to $\nu$ is the sign map. This symmetry is
preserved by the flow, which therefore solves the scalar equations
\begin{equation}\label{BF-eq:scalarflow}
 \dot z_t(x)=x-(2\Phi(z_t(x))-1),\qquad
 z^*(x)=\Phi^{-1}((1+x)/2).
\end{equation}
Writing
$f(z)=2\varphi(z)+z(2\Phi(z)-1)$, its energy is
\[
 V(Z)-V(Z^*)
 =\E\big[f(Z)-XZ-f(Z^*)+XZ^*\big].
\]
The minimizer is bounded by
$A=\Phi^{-1}((1+a)/2)$. The speed in
\eqref{BF-eq:scalarflow} is at most $1+a$.

For a large observation time $t$, choose a symmetric set of mass
$\varepsilon$, set $Z_0=R\operatorname{sgn}X$ there, and set
$Z_0=Z^*(X)$ elsewhere. Take
$R=2(1+a)t+2A+2$ and $\varepsilon=c_0R^{-p}$, using reflected
intervals inside $(0,a)$ and $(-a,0)$. Then
$\E|Z_0|^p\le A^p+c_0$ uniformly. On the spike set, the terminal
latent magnitude at time $t$ is at least $R-(1+a)t$. The function
$f(z)-xz$ grows at least as $(1-a)|z|$ minus a fixed constant.
For large $|z|$, $|2\Phi(z)-1-x|\ge(1-a)/2$. Consequently
\[
 D(t)\ge c\sqrt\varepsilon\,t,\qquad
 E(t)\ge c\varepsilon t,\qquad
 g(t)\ge c\sqrt\varepsilon,
\]
which gives exactly the three powers in
\eqref{BF-eq:momentpowers}. For $p=2$ the distance lower bound is
a positive constant, proving failure of uniform convergence on an
$L^2$ ball.

To obtain arbitrarily slow convergence from one initial value, choose
square-summable positive $a_n$ and rapidly increasing $R_n$. Use
disjoint reflected spike sets of mass $a_n^2/R_n^2$, with values
$\pm R_n$, and use $Z^*$ elsewhere. The initial squared distance is
bounded by a fixed multiple of $\sum_na_n^2$. At
$t_n=R_n/[2(1+a)]$, the $n$th spike alone gives
$D(t_n)\ge ca_n$. Choose $R_n$ so large that
$r(t_n)\le a_n/n$. Their total masses can be made arbitrarily small,
so the required disjoint sets exist. Then $D(t_n)/r(t_n)\to\infty$.

The constants in \eqref{BF-eq:sharpsmoothing} are sharp in the
same model. Fix $x_0\in(0,a)$, put $b=1-x_0$, and use shrinking
reflected intervals around $\pm x_0$ as spike sets. For initial
amplitude $R=2bt$, the positive spike satisfies
$z_t=bt+o(t)$, since $2\Phi(z)-1=1+o(1)$ uniformly along that
part of the trajectory. Off the spike set the solution stays at
$Z^*$. Thus
$tE(t)/D(0)^2\to1/4$. Taking instead
$R=(1+\epsilon)bt$ gives
$tg(t)/D(0)\to(1+\epsilon)^{-1}$; then let
$\epsilon\downarrow0$.

Finally, if $\supp\nu\subset B_M$, convex order puts $X$ in
$B_M$ almost surely. Every subgradient-plan conditional mean also
lies in $B_M$, so the pointwise flow speed is at most $2M$.
Therefore $|Z_t-Z_0|\le2Mt$ almost surely. A finite translation in
radius cannot make an essentially unbounded random variable bounded.
\end{proof}
\section{Sharp global smoothness}
\label{BF-sec:sharpsmoothness}
The diameter of the terminal support determines a sharp global
smoothness constant. This estimate applies to singular terminal laws
and does not require convex order.

\begin{theorem}[Sharp diameter bound]\label{BF-thm:sharpdiameter}
Let $\nu$ have compact support of diameter $D>0$, and put
$L_\nu=D/\sqrt{2\pi}$. For Gaussian reference noise, the lifted
functional $V(Z)=F_{\nu,\gamma_d}(Z)-\E[Z\cdot X]$ satisfies
\begin{align}\label{BF-eq:diametertaylor}
 0&\le V(Z+H)-V(Z)-\langle DV(Z),H\rangle
       \le\frac{L_\nu}{2}\Var_2(H),\\
 \|DV(Z_1)-DV(Z_0)\|_2
   &\le L_\nu\|(Z_1-Z_0)-\E(Z_1-Z_0)\|_2,\label{BF-eq:diameterlip}\\
 \langle DV(Z_1)-DV(Z_0),Z_1-Z_0\rangle
   &\ge L_\nu^{-1}\|DV(Z_1)-DV(Z_0)\|_2^2.\label{BF-eq:diametercoco}
\end{align}
The coefficient $1/\sqrt{2\pi}$ is optimal, already for a
two-point target in dimension one.
\end{theorem}
\begin{proof}
Fix $Z\in L^2$ and let $v$ be a convex transport potential from
$\law(Z)*\gamma_d$ to $\nu$. Normalize $v(0)=0$ and write
$C=\operatorname{conv}(\supp\nu)$. The source density is positive
everywhere, so $\nabla v\in C$ almost everywhere for Lebesgue measure.
Consequently $v$ is globally Lipschitz and every directional derivative
lies between the corresponding extrema of $C$. The dual equality is
integrable: $v(Z+G)\in L^1$, while Fenchel equality and the compactness
of the target give $v^*\in L^1(\nu)$.

Set $u=v*\gamma_d$. For every unit vector $e$, Gaussian integration
by parts gives
\[
 e^{\mathsf T}D^2u(z)e
  =\E[(e\cdot\nabla v(z+G))(e\cdot G)].
\]
If $a_e=\min_{y\in C}e\cdot y$ and
$b_e=\max_{y\in C}e\cdot y$, then the last integrand has its first
factor in $[a_e,b_e]$. Splitting according to the sign of $e\cdot G$
and using $\E(e\cdot G)=0$ yields
\begin{equation}\label{BF-eq:directionalwidth}
 0\le e^{\mathsf T}D^2u(z)e
   \le\frac{b_e-a_e}{\sqrt{2\pi}}
   \le\frac{D}{\sqrt{2\pi}}.
\end{equation}
Differentiation is justified by the bounded gradient of $v$.

The same $v$ is an admissible dual competitor for the source
$\law(Z+H)*\gamma_d$. Hence
\[
 F_{\nu,\gamma_d}(Z+H)-F_{\nu,\gamma_d}(Z)
 \le\E[u(Z+H)-u(Z)]
 \le\E[\nabla u(Z)\cdot H]+\frac{L_\nu}{2}\E|H|^2.
\]
The lower bound follows from convexity. Deterministic translations
change $V$ by an affine function, so replacing $H$ by $H-\E H$
gives \eqref{BF-eq:diametertaylor}.

For completeness, the upper Taylor bound gives cocoercivity without
any differentiability of the transport maps. If $f$ is convex and
satisfies that bound with coefficient $L_\nu$, apply it to
$f-\langle Df(y),\cdot\rangle$ at $x$, in the direction
$-L_\nu^{-1}(Df(x)-Df(y))$. This function is minimized at $y$,
so
\[
 f(x)-f(y)-\langle Df(y),x-y\rangle
 \ge\frac1{2L_\nu}\|Df(x)-Df(y)\|_2^2.
\]
Adding the reversed inequality proves
\eqref{BF-eq:diametercoco}; Cauchy--Schwarz proves the Lipschitz
bound on each fixed-mean slice. Translation invariance of the gradient
gives \eqref{BF-eq:diameterlip} on all of $L^2$.

To prove sharpness, let $S$ be a symmetric random sign, take
$\nu=(\delta_{-D/2}+\delta_{D/2})/2$, and set $Z_t=tS$.
The law of $Z_t+G$ is symmetric and has a positive density, so its
optimal map to $\nu$ is $(D/2)\operatorname{sgn}$. Thus
\[
 DF_{\nu,\gamma_1}(Z_t)
 =\frac D2\bigl(2\Phi(t)-1\bigr)S,
 \qquad
 \lim_{t\to0}\frac{\|DF_{\nu,\gamma_1}(Z_t)
                         -DF_{\nu,\gamma_1}(0)\|_2}
                        {\|Z_t\|_2}
 =\frac D{\sqrt{2\pi}}.
\]
One may take $X=aS$ with $0<a<D/2$, so the example also lies
within the irreducible strict-interior class of the flow theorem.
\end{proof}

\begin{remark}\label{BF-rem:diametercomparison}
For a target contained in a ball of radius $M$, Theorem~\ref{BF-thm:sharpdiameter}
gives the constant $\sqrt{2/\pi}\,M$ in place of the constant $M$
in \cite[Lemma~2.5]{Litvinov}. The diameter formulation is invariant
under translations of the terminal law. All compact-target iteration
bounds below use the sharp constant $L_\nu$.
\end{remark}

\begin{corollary}[A residual certificate]\label{BF-cor:residualcertificate}
Suppose that a fixed-mean bounded slice has curvature $\kappa>0$
and contains a stationary minimizer $Z^*$. If $\nu$ is compact,
then for every $Z$ in that slice,
\[
 \kappa\|Z-Z^*\|_2\le\|DV(Z)\|_2
          \le L_\nu\|Z-Z^*\|_2,
 \qquad
 \frac{\|DV(Z)\|_2^2}{2L_\nu}
 \le V(Z)-V(Z^*)
 \le\frac{\|DV(Z)\|_2^2}{2\kappa}.
\]
In particular the conditional-mean residual bounds both the latent
error and the objective error by explicit quantities.
\end{corollary}
\begin{proof}
Strong monotonicity and Theorem~\ref{BF-thm:sharpdiameter} give the
first two inequalities. The upper energy bound is the
Polyak--\L{}ojasiewicz estimate from strong convexity. For the lower
bound, apply \eqref{BF-eq:diametertaylor} at $Z$ with
$H=-L_\nu^{-1}DV(Z)$ and use the global minimality of $Z^*$.
The gradient is centered because the endpoint means agree.
\end{proof}

\begin{corollary}[Smoothness from directional variation of the reference]
\label{BF-cor:W11smoothness}
Let $q\in\mathcal P_2(\R^d)$ have a density
$f\in W^{1,1}(\R^d)$, and let $\nu$ have compact support.
Define
\[
 w_\nu(e)=\sup_{y\in\supp\nu}e\cdot y
             -\inf_{y\in\supp\nu}e\cdot y,
 \qquad
 L_{q,\nu}=\frac12\sup_{|e|=1}
                         w_\nu(e)\|\partial_e f\|_{L^1}.
\]
The lifted functional has a globally $L_{q,\nu}$-Lipschitz gradient
and satisfies the Taylor and cocoercivity bounds of
Theorem~\ref{BF-thm:sharpdiameter} with that constant. If the
reference also satisfies the positive-component hypothesis, this
constant gives the step sizes and rates in
Theorem~\ref{BF-thm:freeEuler}.
\end{corollary}
\begin{proof}
Absolute continuity of $q$ makes every source $\law(Z)*q$
absolutely continuous, so quadratic transport is unique and the
stability argument in Lemma~\ref{BF-lem:gradient} gives continuous
Fr\'echet differentiability.
An optimal potential may be chosen globally Lipschitz with slopes
in $C=\conv(\supp\nu)$. To see this even if the source lacks full
support, start with any optimal potential $v$ and replace it by
\[
 \widetilde v(w)=
 \sup_{\substack{y\in\supp\nu\\v^*(y)<\infty}}
                    \{w\cdot y-v^*(y)\}.
\]
The affine lower bound on $v^*$ and compactness of the slopes make
this function finite and Lipschitz. It agrees with $v$ at almost
every point of the optimal graph, retaining that graph and its dual
equalities.

Set $u(z)=\int\widetilde v(z+w)f(w)\,dw$. Integration by parts
in the weak sense gives
\[
 e^{\mathsf T}D^2u(z)e
   =-\int(e\cdot\nabla\widetilde v(z+w))\,
                                      \partial_ef(w)\,dw.
\]
The derivative $\partial_ef$ has integral zero. Its positive and
negative parts each have mass $\|\partial_ef\|_1/2$, whereas
the first factor lies in an interval of length $w_\nu(e)$.
Thus $0\preceq D^2u\preceq L_{q,\nu}I$. Boundedness of
$\nabla\widetilde v$ and translation continuity in $L^1$ justify
the derivative formula and its continuity. Use the same potential as
a dual competitor after changing $Z$, and repeat the Taylor and
cocoercivity argument of Theorem~\ref{BF-thm:sharpdiameter}.
\end{proof}
\section{Calibration without a projection radius}
\label{BF-sec:unprojected}
The inward estimate supplies the bounded region needed by an
iteration. A radius need not be chosen as part of the algorithm.
The proximal construction also applies when the reference has atoms
and the functional is not differentiable.

\begin{theorem}[Unconstrained proximal calibration]
\label{BF-thm:freeprox}
Under Theorem~\ref{BF-thm:generalflow}, let $h_n>0$ and define on
the full Hilbert space
\begin{equation}\label{BF-eq:freeprox}
 Z_{n+1}=\mathop{\rm argmin}_{Z\in\mathsf H}
       \left\{V_q(Z)+\frac{\|Z-Z_n\|_2^2}{2h_n}\right\},
 \qquad H_n=\sum_{j<n}h_j.
\end{equation}
Every step exists uniquely and preserves the latent mean. Normalize
that mean to zero. On each prescribed initial $L^2$ ball around
$Z^*$ there are $R,\delta,C,\kappa>0$, independent of the steps,
such that
\begin{equation}\label{BF-eq:proxtail}
 |Z_n|\le R+(|Z_0|-R-\delta H_n)_+
\end{equation}
and
\begin{equation}\label{BF-eq:proxrestart}
 \|Z_n-Z^*\|_2\le\inf_{0\le k\le n}
 \left\{\big\|(|Z_0|-R-\delta H_k)_+\big\|_2
       +C\prod_{j=k}^{n-1}(1+\kappa h_j)^{-1}\right\}.
\end{equation}
Consequently $H_n\to\infty$ implies strong convergence for every
$Z_0\in L^2$. If $Z_0$ is bounded, the iterates remain uniformly
bounded and, with the curvature of their common bounded region,
\begin{equation}\label{BF-eq:freeproxrate}
 \|Z_n-Z^*\|_2
   \le\prod_{j<n}(1+\kappa h_j)^{-1}\|Z_0-Z^*\|_2.
\end{equation}
For $0\le k<n$, put $a_{n-1}=(Z_{n-1}-Z_n)/h_{n-1}$.
The energy and the actual proximal residual satisfy
\begin{equation}\label{BF-eq:proxsharpsmoothing}
 V_q(Z_n)-V_q(Z^*)\le
     \frac{\|Z_k-Z^*\|_2^2}{4(H_n-H_k)},\qquad
 \|a_{n-1}\|_2\le\frac{\|Z_k-Z^*\|_2}{H_n-H_k}.
\end{equation}
If the steps are bounded above and $H_n\to\infty$, all the
moment and exponential-tail rates in
Corollary~\ref{BF-cor:momentrates} hold with time $H_n$, with a
possibly changed exponential constant. The constants in
\eqref{BF-eq:proxsharpsmoothing} are optimal.
\end{theorem}
\begin{proof}
The proximal objective is coercive and strongly convex, so it has
one minimizer. Its optimality condition gives
$a_n=(Z_n-Z_{n+1})/h_n\in\partial V_q(Z_{n+1})$.
The subgradients are centered, which proves mean preservation.
Resolvents of a monotone operator are nonexpansive; explicitly,
subtract two optimality conditions and take their scalar product
with the difference of the new iterates. In particular
$\|Z_n-Z^*\|_2$ is nonincreasing. The laws of all iterates under
consideration therefore have a common second-moment bound.

Apply Lemma~\ref{BF-lem:qinward} to $a_n$ at $Z_{n+1}$. If
$|Z_{n+1}|>R$, then
\[
 Z_n\cdot Z_{n+1}
   =|Z_{n+1}|^2+h_na_n\cdot Z_{n+1}
   \ge |Z_{n+1}|^2+h_n\delta|Z_{n+1}|.
\]
Cauchy--Schwarz gives
$|Z_{n+1}|\le|Z_n|-h_n\delta$ in this case. Thus
\[
 |Z_{n+1}|\le\max\{R,|Z_n|-h_n\delta\},
\]
which proves \eqref{BF-eq:proxtail} by induction. For bounded
initial data this bounds every iterate, irrespective of the size of
the steps. Strong monotonicity on that region gives
\[
 (1+\kappa h_n)\|Z_{n+1}-Z^*\|_2
       \le\|Z_n-Z^*\|_2,
\]
and proves \eqref{BF-eq:freeproxrate}. Apply nonexpansiveness to
the remaining proximal steps after a centered truncation at step
$k$. The truncation estimate and the uniform bounded-restart
argument in Theorem~\ref{BF-thm:tailrates} prove
\eqref{BF-eq:proxrestart}. If $H_n\to\infty$, then
$\sum_n\log(1+\kappa h_n)=\infty$. First let $n\to\infty$
with $k$ fixed and then let $k\to\infty$ to obtain strong
convergence.

The exact generic energy and residual bounds in \eqref{BF-eq:proxsharpsmoothing} were proved in \cite[Theorem~4.1]{THG} and \cite{GuYang}, respectively. For the short Lyapunov proof used here, write
$D_n=\|Z_n-Z^*\|_2$ and $E_n=V_q(Z_n)-V_q(Z^*)$.
Monotonicity at successive iterates yields
\[
 \|a_n\|_2^2\le\langle a_{n-1},a_n\rangle,
 \quad\text{so}\quad \|a_n\|_2\le\|a_{n-1}\|_2.
\]
Convexity and the proximal identity also give
\[
 E_n-E_{n+1}\ge h_n\|a_n\|_2^2,
 \qquad
 D_n^2-D_{n+1}^2
       \ge2h_nE_{n+1}+h_n^2\|a_n\|_2^2.
\]
For a fixed starting index $k$, these inequalities show that
\[
 D_n^2+2(H_n-H_k)E_n+(H_n-H_k)^2\|a_{n-1}\|_2^2
\]
is nonincreasing for $n\ge k+1$ and is at most $D_k^2$.
Indeed, on adding the three successive differences, all coefficients
of $\|a_n\|_2^2$ cancel. Since
$E_n\le\langle a_{n-1},Z_n-Z^*\rangle\le\|a_{n-1}\|_2D_n$,
the same arithmetic as in \eqref{BF-eq:sharpsmoothing} proves
\eqref{BF-eq:proxsharpsmoothing}.

If $h_n\le h_*$, then
\[
 \prod_{j=k}^{n-1}(1+\kappa h_j)^{-1}
 \le\exp\left[-\frac{\log(1+\kappa h_*)}{h_*}(H_n-H_k)\right].
\]
One may choose $H_k$ within $h_*$ of a prescribed fraction of
$H_n$. The tail proof and the last-unit-interval smoothing argument
then give all the asserted rates.

For sharpness, use the scalar spike family from
Proposition~\ref{BF-prop:tailsharp}. Symmetry is preserved by the
unique proximal step, and on a positive spike the implicit equation is
$z_{n+1}=z_n-h_n(2\Phi(z_{n+1})-1-x)$.
While its values remain of order $H_n$, the accumulated Gaussian
correction is exponentially small. The amplitudes $2bH_n$ and
$(1+\epsilon)bH_n$ used there give the constants $1/4$ and $1$.
\end{proof}

\begin{lemma}[The contraction factor on bounded variables]
\label{BF-lem:sharpstep}
Let $f$ have globally $L$-Lipschitz gradient and be
$\kappa$-strongly convex on a fixed-mean $L^\infty$ ball.
Suppose $Z_0,Z_1$ lie in a strictly smaller concentric ball,
and that $Df(Z_1)-Df(Z_0)$ is centered and bounded. Then, for $h>0$,
\begin{equation}\label{BF-eq:sharpstep}
 \|(Z_1-Z_0)-h(Df(Z_1)-Df(Z_0))\|_2
 \le\max\{|1-h\kappa|,|1-hL|\}\,\|Z_1-Z_0\|_2.
\end{equation}
\end{lemma}
\begin{proof}
Put $d=Z_1-Z_0$ and $g=Df(Z_1)-Df(Z_0)$. The finite-dimensional
space $E=\operatorname{span}\{d,g\}$ consists of centered bounded
variables. A neighborhood of the segment $Z_0+[0,1]d$ in
$Z_0+E$ is therefore inside the larger $L^\infty$ ball. Restrict
$f$ to this plane and mollify on that neighborhood. The Hessians of
the mollifications have spectra in $[\kappa,L]$. Integrating their
Hessians along the segment and passing to a subsequence gives a
self-adjoint operator $A:E\to E$ with
$\kappa I\preceq A\preceq LI$ and $Ad=g$. The projected gradient
difference equals $g$ because $g\in E$. The spectral bound on
$I-hA$ gives \eqref{BF-eq:sharpstep}. This argument uses only a
finite-dimensional neighborhood; an $L^\infty$ ball need not have
interior in the ambient Hilbert norm.
\end{proof}

\begin{theorem}[Unconstrained gradient iteration]
\label{BF-thm:freeEuler}
Assume the hypotheses of Theorem~\ref{BF-thm:generalflow}, that
$\nu$ has compact support of diameter $D>0$, and that $V_q$ has
globally $L$-Lipschitz gradient. For a constant step $0<h<2/L$, set
\begin{equation}\label{BF-eq:freeEuler}
 Z_{n+1}=Z_n-hDV_q(Z_n).
\end{equation}
Every bounded initialization gives a uniformly bounded sequence and
\begin{equation}\label{BF-eq:Eulergeometric}
 \|Z_n-Z^*\|_2
\le\rho_h^n\|Z_0-Z^*\|_2,\qquad
 \rho_h=\max\{|1-h\kappa|,|1-hL|\},
\end{equation}
for the curvature $0<\kappa\le L$ of a common bounded region.
The region and $\kappa$ can be chosen independently of
$0<h<2/L$. Thus the step $h=2/(L+\kappa)$ is available and gives
the factor $(L-\kappa)/(L+\kappa)$. There is no projection step.
For every $L^2$ initialization the
sequence converges strongly. It satisfies a tail bound of the form
\eqref{BF-eq:proxrestart}, with $H_k=kh$, a fixed positive radial
speed and a geometric factor in $n-k$. In particular the three
moment powers in \eqref{BF-eq:momentpowers}, and the
exponential-tail conclusions, hold in discrete time as well.

One may take $L=D/\sqrt{2\pi}$ for Gaussian reference. For an
absolutely continuous reference, the constant in
Corollary~\ref{BF-cor:W11smoothness} below is also available.
\end{theorem}
\begin{proof}
Global cocoercivity gives, for the centered difference from a
stationary minimizer,
\[
 \|Z-hDV_q(Z)-Z^*\|_2^2
 \le\|Z-Z^*\|_2^2-h(2-hL)
                \langle DV_q(Z),Z-Z^*\rangle.
\]
It also makes the update nonexpansive between arbitrary starting
points. Hence all iterates have a common second-moment bound and
the inward lemma supplies $R_0,\delta>0$. Both $X$ and the
conditional terminal mean lie in $\conv(\supp\nu)$, so
$|DV_q(Z_n)|\le D$ pointwise. For $r=|Z_n|\ge R_0$,
\[
 |Z_{n+1}|^2\le r^2-2h\delta r+h^2D^2.
\]
Choose $R_1\ge\max\{R_0,2D^2/(L\delta),2\delta/L\}$ and put
$R=R_1+2D/L$, independently of the step. Above $R_1$ the radius decreases by at least
$h\delta/2$; below $R_1$ the next radius is at most $R$.
Consequently
\[
 |Z_n|\le R+(|Z_0|-R-nh\delta/2)_+.
\]
Bounded starts are therefore confined, uniformly over $0<h<2/L$.
Take the curvature on a slightly larger bounded ball. The gradients
are pointwise bounded by $D$, so Lemma~\ref{BF-lem:sharpstep}
proves \eqref{BF-eq:Eulergeometric}, including the stated optimized
step. Centered
truncation, nonexpansiveness and bounded restarts prove the tail
bound, exactly as for the flow and the proximal sequence.

For completeness, the standard energy and residual estimates also
transfer the powers. Put $c_h=\min\{1,2-hL\}>0$. Convex
$L$-smoothness gives
\[
 E_n\le\langle DV_q(Z_n),Z_n-Z^*\rangle
                 -\frac1{2L}\|DV_q(Z_n)\|_2^2,
 \qquad
 E_n\ge\frac1{2L}\|DV_q(Z_n)\|_2^2.
\]
It follows that $D_n^2-D_{n+1}^2\ge2hc_hE_n$.
The descent inequality gives
$E_n-E_{n+1}\ge h(1-hL/2)\|DV_q(Z_n)\|_2^2$;
cocoercivity makes the residual norms nonincreasing. Summation over
two consecutive time intervals of comparable length yields, for
$n-k\ge2$,
\[
 E_n\le\frac{D_k^2}{2hc_h(n-k)},\qquad
 \|DV_q(Z_n)\|_2\le\frac{C_hD_k}{h(n-k)},
\]
where $C_h$ depends only on $hL$. Combine these with the tail bound
at an intermediate index. This gives the same moment exponents and,
over a fixed number of final steps, the squared exponential energy
rate.

The spike construction from Proposition~\ref{BF-prop:tailsharp}
also proves that the three moment powers are optimal for both
discrete schemes. On its large positive spikes, the explicit update
is $z_{n+1}=z_n-h(2\Phi(z_n)-1-x)$; the implicit update was
displayed above. Both agree with constant-speed motion up to a
Gaussian error tending to zero uniformly over the relevant time
interval. Off the spike set they remain at the exact stationary map.
\end{proof}

\subsection{Constrained and inexact proximal steps}
The following form remains useful when a specified convex feasible set is part of the calibration problem. Fix a slice $\mathsf K_{R,m}$ containing a stationary minimizer $Z^*$ and let $\kappa$ be its curvature modulus.

\begin{proposition}[Proximal iteration]\label{BF-prop:proximal}
For $h>0$ and $Z_0\in\mathsf K_{R,m}$, define
\begin{equation}\label{BF-eq:proxiteration}
 Z_{n+1}=\mathop{\rm argmin}_{Z\in\mathsf K_{R,m}}
 \left\{V_q(Z)+\frac1{2h}\|Z-Z_n\|_2^2\right\}.
\end{equation}
The minimizer exists uniquely and
\begin{equation}\label{BF-eq:proxrate}
 \|Z_n-Z^*\|_2\le(1+h\kappa)^{-n}\|Z_0-Z^*\|_2.
\end{equation}
If the optimality condition at step $n$ has an additive error $e_n\in\mathsf H$, its distance satisfies the corresponding estimate
\[
 \|Z_{n+1}-Z^*\|_2
 \le\frac{\|Z_n-Z^*\|_2+h\|e_n\|_2}{1+h\kappa}.
\]
\end{proposition}
\begin{proof}
Weak lower semicontinuity, coercivity of the quadratic term, and strict convexity give existence and uniqueness. The optimality inclusion is
$(Z_n-Z_{n+1})/h\in \partial V_q(Z_{n+1})+N_{\mathsf K_{R,m}}(Z_{n+1})$, where $N$ is the normal cone. Compare with $0\in \partial V_q(Z^*)+N_{\mathsf K_{R,m}}(Z^*)$. Strong monotonicity of $\partial V_q$ and monotonicity of the normal cone give $(1+h\kappa)\|Z_{n+1}-Z^*\|_2^2 \le\langle Z_n-Z^*,Z_{n+1}-Z^*\rangle$. Cauchy--Schwarz proves \eqref{BF-eq:proxrate}; including $e_n$ proves the last estimate.
\end{proof}

\section{Complete law calibration without dual attainment}
\label{BF-sec:fullkernelcalibration}
The convergence of the terminal allocation needs less geometry than
convergence of the latent variable. Fix $1\le r\le2$ and let $r'$ be
its conjugate exponent, with $r'=\infty$ when $r=1$. Assume
$\mu\preceq_{\rm cx}\nu$ and
\begin{equation}\label{BF-eq:kernelholdermoments}
 \mathbb E|\Xi|^r<\infty,\qquad
 M_{r'}:=\|Y\|_{L^{r'}(\nu)}<\infty.
\end{equation}
At $r=1$ the second condition means bounded terminal support. For
$r>1$ the target may be unbounded, and $\mu,\nu\in\mathcal P_2$ follow
because $r'\ge2$ and $\mu\preceq_{\rm cx}\nu$. We impose no
irreducibility, interior-support or affine-span hypothesis. The kernel
is merely measurable, and conditional centering is unnecessary. For $X\sim\mu$ and $\mathcal L(\Xi\mid X=x)=q_x$, write
$\lambda=\mathcal L(X,\Xi)$ and define on $L^2(\mu)$
\[
 F(Z)=V_{q_\cdot}(Z)
  =\operatorname{MCov}(\mathcal L(Z(X)+\Xi),\nu)-\mathbb E[Z\cdot X].
\]

Let $E=\operatorname{span}(\operatorname{supp}\nu-\operatorname{supp}\nu)$
and $k=\dim E$. We use the reference nondegeneracy condition that the
projection of $q_x$ onto $E$ gives zero mass to every Borel subset of
$E$ of Hausdorff dimension at most $k-1$, for $\mu$-almost every $x$.
When $k=0$ the condition is vacuous. Absolute continuity of the
projected references is sufficient. The
conjugate-moment formulation is natural in maximal covariance; here it
supports convergence of the complete Hilbert flow and of its exact
proximal discretizations even when the dual infimum is unattained.

\begin{theorem}[Full-law calibration at conjugate moments]
\label{BF-thm:fullkernelcalibration}
Under the preceding hypotheses, let $\mathcal P_\lambda$ be the lifted
allocations with source marginal $\lambda$, terminal marginal $\nu$
and $\mathbb E[Y\mid X]=X$. Then
\begin{equation}\label{BF-eq:compactkernelduality}
 p:=\max_{\Gamma\in\mathcal P_\lambda}\mathbb E_\Gamma[\Xi\cdot Y]
     =\inf_{Z\in L^2(\mu)}F(Z).
\end{equation}
The primal maximum always exists. The dual infimum need not be attained.
When the terminal support is bounded, the same value is the infimum over
$L^1(\mu)$.

Let $Z_t$ be the Hilbert subgradient flow from any $L^2$ start, and
choose at each positive time an optimal allocation representing its
minimal-norm subgradient $g_t$, the negative right derivative of the
flow. Then
\begin{equation}\label{BF-eq:fullkernelcalibration}
 F(Z_t)\longrightarrow p,\qquad
 \|g_t\|_2\longrightarrow0,\qquad
 \mathbb E[\Xi\cdot Y_t]\longrightarrow p.
\end{equation}
Every weak accumulation point of the lifted allocation laws is primal
optimal. The same assertions hold for exact proximal iterations with
arbitrary positive steps whose cumulative times tend to infinity,
using the subgradients specified by their optimality equations.

If the reference nondegeneracy condition holds, the primal
optimizer is unique. It has the form
$Y_*=T_*(X,\Xi)$ for a measurable map $T_*$, whose sections in $\Xi$
are gradients of convex functions almost surely. In this case
\begin{equation}\label{BF-eq:completeoutputcalibration}
 \mathbb E|Y_t-T_*(X,\Xi)|^2\longrightarrow0,
 \qquad
 \int W_2^2\bigl(\mathcal L(Y_t\mid X=x),
                    \mathcal L(Y_*\mid X=x)\bigr)\,\mu(dx)
          \longrightarrow0.
\end{equation}
The proximal allocations satisfy the same conclusion. Thus complete
conditional terminal laws converge even when the latent variables have
no minimizer to converge to.
\end{theorem}

\begin{proof}
Let $\mathcal G=\Pi(\lambda,\nu)$ and set
\[
 \mathcal C=\{(h_\Gamma,c_\Gamma):\Gamma\in\mathcal G\},\qquad
 h_\Gamma(X)=\mathbb E_\Gamma[Y\mid X],\quad
 c_\Gamma=\mathbb E_\Gamma[\Xi\cdot Y].
\]
This is a convex compact subset of $L^2(\mu)_{\rm weak}\times\mathbb R$.
Indeed, fixed-marginal couplings are weakly compact. Bounded continuous
tests of $X$, followed by their density in $L^2(\mu)$ and the bound
$\|h_\Gamma\|_2\le\sqrt{m_2(\nu)}$, pass the conditional means weakly
in $L^2$. For $r>1$, the costs $\Xi\cdot Y$ are uniformly integrable:
on $\{|\Xi||Y|>N\}$, split into $|\Xi|>\sqrt N$ and
$|Y|>\sqrt N$ and apply H\"older's inequality to obtain the bound
\[
 M_{r'}\left(\mathbb E[|\Xi|^r
                     \mathbf1_{\{|\Xi|>\sqrt N\}}]\right)^{1/r}
 +\|\Xi\|_r\left(\int_{|y|>\sqrt N}|y|^{r'}\nu(dy)\right)^{1/r'}.
\]
Both terms tend to zero. At $r=1$, bounded terminal support instead
gives the truncation error
$M_\infty\mathbb E[|\Xi|\mathbf1_{\{|\Xi|>N\}}]$.
Truncation therefore passes $c_\Gamma$ under weak convergence.
A martingale coupling of the endpoints, with $\Xi$ conditionally
independent of $Y$ given $X$, proves that the slice $h_\Gamma=X$ is
nonempty. Compactness therefore gives its maximum $p$.

The covariance envelope is
\[
 F(Z)=\max_{(h,c)\in\mathcal C}\{\langle Z,h-X\rangle+c\}.
\]
Weak duality gives $F(Z)\ge p$. For completeness, separate the point
$(X,p+\varepsilon)$ from the closed convex set
$\mathcal C-(\{0\}\times[0,\infty))$. The separating functional has
positive coefficient in the last coordinate: that coefficient is
nonnegative because the set is downward closed, and it cannot vanish
because $(X,p)$ belongs to the set. Dividing by that coefficient gives
some $Z\in L^2(\mu)$ with $F(Z)<p+\varepsilon$. This proves \eqref{BF-eq:compactkernelduality}. The functional is
globally Lipschitz on $L^2$, with constant
$\sqrt{m_2(\nu)}+\sqrt{m_2(\mu)}$. When the terminal support is
bounded, it is also Lipschitz in the latent $L^1$ norm, so bounded
truncations give the additional $L^1$ assertion.

Write $s=t$ for a flow time, or $s=S_n=\sum_{j=1}^n h_j$ for a
proximal iterate. The subgradient inequality and its squared-distance
identity give, for every fixed $U\in L^2(\mu)$,
\begin{align}
 F(Z_s)-p&\le F(U)-p+\frac{\|Z_0-U\|_2^2}{2s},
       \label{BF-eq:kerneloutputevi}\\
 \|Z_s-U\|_2^2&\le\|Z_0-U\|_2^2+2s(F(U)-p).
       \label{BF-eq:kerneloutputdistance}
\end{align}
The energy is nonincreasing. Its dissipation is
$\int_0^\infty\|g_t\|_2^2dt<\infty$ for the flow and
$\sum_jh_j\|g_j\|_2^2<\infty$ for proximal iterations. The subgradient
norms are nonincreasing. For the flow this follows by applying
semigroup nonexpansiveness to time increments and taking right
derivatives. For proximal iterations, monotonicity gives
\[
 \langle g_j-g_{j+1},Z_j-Z_{j+1}\rangle
   =h_{j+1}\langle g_j-g_{j+1},g_{j+1}\rangle\ge0.
\]
Consequently $\sqrt{s}\|g_s\|_2\to0$. The second bound in
\eqref{BF-eq:kerneloutputdistance}, followed by $F(U)\downarrow p$,
gives $\|Z_s\|_2=o(\sqrt{s})$. In particular
$\langle Z_s,g_s\rangle\to0$.

The representation of Hilbert subgradients by optimal allocations uses
only the compactness of $\mathcal C$ just proved. For the chosen
allocation its covariance identity reads
\[
 \mathbb E[\Xi\cdot Y_s]=F(Z_s)-\langle Z_s,g_s\rangle.
\]
Equation~\eqref{BF-eq:kerneloutputevi} now proves all the limits in
\eqref{BF-eq:fullkernelcalibration}. Any weak limit of the lifted
allocations retains the fixed source and terminal marginals. Bounded
continuous tests of $X$ pass the martingale condition because
$\|g_s\|_2\to0$ and the endpoint first moments are uniformly
integrable. The same uniform integrability passes the covariance cost, so the
limit is primal optimal.

To prove uniqueness, first work in the affine span of the terminal
law. Both endpoints have the same constant component perpendicular to
$E$. The perpendicular part of the reference contributes a fixed
marginal constant to the covariance objective, so it does not affect
optimal allocations. If $k=0$, the terminal variable is constant and
uniqueness is immediate. For $k>0$, disintegrate a primal optimizer
over $X=x$.
Its conditional plan must maximize covariance from the projected reference to its own
conditional terminal law in $E$. Otherwise a measurable choice of improved
conditional plans would preserve both endpoint marginals and the
martingale constraint while increasing the objective. Such choices
exist by measurable selection for optimal transport kernels; the conditional conjugate moments ensure that their costs are finite
and measurable.

Every optimal covariance plan in the intrinsic space is cyclically
monotone and therefore
supported on the subdifferential of a proper convex function. The
boundary of its convex domain, and its nondifferentiability set in the
interior, have Hausdorff dimension at most $k-1$ in $E$. A lower-dimensional
domain is itself contained in a hyperplane and cannot carry the
projected reference.
The reference nondegeneracy condition therefore makes the conditional
optimal plan a gradient graph. If there were two primal
optimizers, their average would also be optimal and would consequently
be a graph over the same fixed source $(X,\Xi)$. Each of the two
original plans is dominated by twice that average, so both must be
that same graph. This proves uniqueness and the representation by
$T_*$.

Every subsequential weak limit is consequently this unique graph.
To obtain the stronger output convergence, approximate $T_*$ in
$L^2(\lambda)$ by bounded continuous maps $T^{(k)}$. Since the terminal
marginal is always $\nu$, Cauchy--Schwarz gives, uniformly in $s$,
\[
 \left|\mathbb E[Y_s\cdot(T_*-T^{(k)})(X,\Xi)]\right|
 \le\sqrt{m_2(\nu)}\,\|T_*-T^{(k)}\|_{L^2(\lambda)}.
\]
For fixed $k$, weak convergence and the fixed terminal tails pass the
cross term with $T^{(k)}$. Letting $k\to\infty$ yields
$\mathbb E[Y_s\cdot T_*(X,\Xi)]\to m_2(\nu)$.
Both square-norm terms also equal $m_2(\nu)$, so expanding the square
proves \eqref{BF-eq:completeoutputcalibration}. Conditioning this
coupling on $X$ proves the conditional Wasserstein assertion.
\end{proof}

\begin{corollary}[Atomic reference approximation without a time restriction]
\label{BF-cor:globalatomiccalibration}
Assume the baseline kernel in
Theorem~\ref{BF-thm:fullkernelcalibration} satisfies the reference
nondegeneracy condition. Let $q^n_x$ be arbitrary measurable reference
kernels with finite global $r$th moments and
\[
 \delta_n=\left(\int W_r^r(q_x^n,q_x)\,\mu(dx)\right)^{1/r}
      \longrightarrow0.
\]
They may be purely atomic and need not have a uniform conditional
moment bound. Start each corresponding flow from a latent variable
with a common $L^2$ bound. At any times $t_n\to\infty$, the complete
conditional terminal laws of the selected flow allocations converge
to the unique baseline optimizer in the integral of $W_2^2$.
The same conclusion holds for exact proximal schemes with arbitrary
positive steps and cumulative times $S_n\to\infty$. There is no
restriction relating $\delta_n$ to $t_n$ or $S_n$.

Any sequence of primal optimal allocations for the approximating
reference kernels has the same complete conditional-law limit.
\end{corollary}

\begin{proof}
Put $F_n=V_{q^n_\cdot}$ and $p_n=\inf F_n$. Conditional optimal $W_r$
couplings and H\"older's inequality give
\[
 \sup_Z|F_n(Z)-F(Z)|\le M_{r'}\delta_n,
 \qquad |p_n-p|\le M_{r'}\delta_n.
\]
Thus the initial energy gaps are uniformly bounded. Use
\eqref{BF-eq:kerneloutputevi}--\eqref{BF-eq:kerneloutputdistance}
with the same fixed bounded competitor $U$ for every $n$. Let
$s_n=t_n$ or $s_n=S_n$. First let $n\to\infty$, and then let
$F(U)\downarrow p$. The resulting bounds give
\[
 F_n(Z^n_{s_n})-p_n\to0,\qquad
 \frac{\|Z^n_{s_n}\|_2}{\sqrt{s_n}}\to0.
\]
Monotonicity of the speeds and the uniform energy-dissipation bound
give $\sqrt{s_n}\|g^n_{s_n}\|_2\le C$. Hence
$\langle Z^n_{s_n},g^n_{s_n}\rangle\to0$ and
$\|g^n_{s_n}\|_2\to0$. The covariance identity therefore makes the
selected allocations asymptotically primal optimal for their own
references.

Couple $\Xi_n$ to $\Xi$ conditionally in $W_r$ and glue each selected
allocation to this coupling over the fixed source $(X,\Xi)$. Replacing
$\Xi_n$ by $\Xi$ changes its covariance cost by at most $M_{r'}\delta_n$.
The argument in Theorem~\ref{BF-thm:fullkernelcalibration} now shows
that every weak limit is the unique baseline primal graph, and that
the output converges in $L^2$ on this common source. Conditional
Wasserstein convergence follows. Primal optimal approximating
allocations have zero residual and value $p_n$ from the outset, so the
same argument applies directly.
\end{proof}

\begin{example}[A circular allocation set and an unattained dual]
\label{BF-ex:allocationdisk}
Take $\mu=\nu=(\delta_{-1}+\delta_1)/2$ and let the independent
reference have density
\[
 f(\xi)=\frac{1}{2(1+\xi^2)^{3/2}}.
\]
It is centered, has $\mathbb E|\Xi|=1$ and has infinite second moment.
Every centered latent variable is $Z=zX$. For an allocation with
terminal law $\nu$, write
$\mathbb E[Y\mid X]=hX$ and $c=\mathbb E[\Xi Y]$.
The complete feasible set of pairs $(h,c)$ is the closed unit disk.
In these coordinates,
\begin{equation}\label{BF-eq:allocationdisk}
 V(z)=\max_{h^2+c^2\le1}\{z(h-1)+c\}
      =\sqrt{1+z^2}-z,
 \qquad
 (h_z,c_z)=\frac{(z,1)}{\sqrt{1+z^2}}.
\end{equation}
The martingale condition is $h=1$, so its unique feasible point is
$(1,0)$. The dual infimum is zero and is unattained. Nevertheless the
flow satisfies
\[
 \dot z=1-\frac{z}{\sqrt{1+z^2}},\qquad
 z_t\sim(3t/2)^{1/3},\qquad
 \mathbb E|Y_t-X|^2
     =2\left(1-\frac{z_t}{\sqrt{1+z_t^2}}\right)
     \sim(3t/2)^{-2/3}.
\]
The latent variable diverges while the complete martingale allocation
converges. Figure~\ref{BF-fig:allocationdisk} shows the dual geometry
used in Theorem~\ref{BF-thm:fullkernelcalibration}.
\end{example}
\begin{proof}
The reference distribution function is
$Q(u)=(1+u/\sqrt{1+u^2})/2$.
Among couplings of $\Xi$ to a sign of prescribed mean $h$, monotone
threshold allocation maximizes covariance. The threshold is
$-h/\sqrt{1-h^2}$, and direct integration gives the maximum
$\sqrt{1-h^2}$. Antimonotone allocation gives its negative. The two
initial states have conditional means $h$ and $-h$, because the
terminal marginal is symmetric, and yield the same extrema.
Mixing the extremal allocations gives every point between them.
This proves the disk description, including the endpoints by limits.
Maximizing its linear functional gives
\eqref{BF-eq:allocationdisk}. Since
$\dot z\sim1/(2z^2)$ as $z\to\infty$, integration gives the cubic
scale. The two sign variables disagree with probability $(1-h_z)/2$,
which proves the exact squared-error formula and its asymptotic.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.1cm,y=2.1cm,>=Stealth,font=\small]
 \fill[Teal!10] (0,0) circle[radius=1];
 \draw[Teal,thick] (0,0) circle[radius=1];
 \draw[->,gray] (-1.15,0)--(1.82,0) node[above right] {$h$};
 \draw[->,gray] (0,-1.12)--(0,1.47) node[above] {$c$};
 \draw[densely dashed,gray] (1,-.95)--(1,1.35);
 \draw[Blue,thick] (-.14,1.31866)--(1.20,.38066);
 \draw[Coral,thick] (.47,1.29607)--(1.20,-.16393);
 \fill[Blue] (.573462,.819232) circle[radius=.025];
 \fill[Coral] (.894427,.447214) circle[radius=.025];
 \fill[Ink] (1,0) circle[radius=.03];
 \node[anchor=north east,text=Ink] at (.97,-.08) {$(1,0)$};
 \node[text=Teal] at (-.50,-.42) {$\mathcal C$};
 \node[anchor=west,text=Blue] at (1.28,.82) {$z=0.7$};
 \node[anchor=west,text=Coral] at (1.28,.51) {$z=2$};
 \node[anchor=west,align=left] at (1.28,-.58)
   {$h=1$: martingale\\constraint};
 \draw[Blue,densely dashed] (1,.52066)--(1.20,.82);
 \draw[Coral,densely dashed] (1,.23607)--(1.20,.51);
\end{tikzpicture}
\caption{An exact allocation set for Example~\ref{BF-ex:allocationdisk}.
The supporting line $z(h-1)+c=V(z)$ meets the martingale line $h=1$
at height $V(z)>0$. These heights tend to zero as $z\to\infty$,
while the maximizing allocations approach $(1,0)$. Finite dual
attainment is unnecessary for convergence of the full terminal law.}
\label{BF-fig:allocationdisk}
\end{figure}

\section{Integrable latent minimizers and quantitative kernel flows}
\label{BF-sec:kernelflow}
For compact endpoints, irreducibility and strict interior initial support
imply a uniform product component in a martingale coupling. This gives
integrable latent minimizers and one common potential for every measurable
reference kernel with a finite global first moment. A bounded conditional
first moment gives bounded minimizers. A common positive density component
then supplies quantitative convergence. The product component itself
was proved in the September paper \cite[Lemma~11.14]{Ercan}; its
first-moment coercivity consequence below yields the measurable-kernel
attainment and integrability theorems.

Let $X\sim\mu$ and fix a probability kernel $x\mapsto q_x$. On the
fixed joint source space let $\mathcal L(\Xi\mid X=x)=q_x$ and put
\begin{equation}\label{BF-eq:kernelfunctional}
 V_{q_\cdot}(Z)
 =\operatorname{MCov}(\mathcal L(Z(X)+\Xi),\nu)
          -\mathbb E[Z\cdot X],\qquad Z\in L^1(\sigma(X)).
\end{equation}
A compact terminal law makes the covariance maximum finite for every
integrable first marginal. Thus \eqref{BF-eq:kernelfunctional} remains
meaningful when $\Xi$ has no second moment. Its Hilbert subgradient
flow is defined by restricting the functional to $L^2(\sigma(X))$.

\begin{proposition}[Uniform product component and first-moment coercivity]
\label{BF-prop:productcomponent}
Let $\mu\preceq_{\rm cx}\nu$ be compactly supported and irreducible,
let $\nu$ have full affine span, and suppose
\[
 K=\operatorname{conv}(\operatorname{supp}\mu)
       \Subset I=\operatorname{int}\operatorname{conv}(\operatorname{supp}\nu).
\]
Write $m$ for the common mean. There exist $s>0$ and $\delta>0$ such that
\begin{equation}\label{BF-eq:radialproduct}
 \bigl(x\mapsto m+(1+s)(x-m)\bigr)_\#\mu\preceq_{\rm cx}\nu,
 \qquad
 \pi\ge\delta\,\mu\otimes\nu
 \quad\hbox{for some }\pi\in\mathcal M(\mu,\nu).
\end{equation}
The two assertions are equivalent with $\delta=s/(1+s)$.

For every compact convex $L\Subset I$ containing $K$ and $m$ in its
interior there is $C_L<\infty$ such that every finite convex $\psi$,
normalized by $\psi\ge0$ and $\psi(m)=0$, satisfies
\begin{equation}\label{BF-eq:quantitativejensen}
 \sup_L\psi\le C_L
      \left(\int\psi\,d\nu-\int\psi\,d\mu\right).
\end{equation}
After centering the endpoints, let $\Sigma_\nu=\int yy^\top\nu(dy)$ and
$L_\nu=\sup_{y\in\operatorname{supp}\nu}|\Sigma_\nu^{-1}y|$.
Then every centered integrable $Z=Z(X)$ satisfies
\begin{equation}\label{BF-eq:Lonecoercivity}
 V_0(Z):=\operatorname{MCov}(\mathcal L(Z),\nu)-\mathbb E[Z\cdot X]
       \ge c_0\mathbb E|Z|,
 \qquad c_0=\frac{\delta}{2L_\nu}>0.
\end{equation}
\end{proposition}

\begin{proof}
The product-component and dilation assertions are the compact-target
case of \cite[Lemma~11.14]{Ercan}. We give the compactness argument in
full because its quantitative normalization is used below.
We first construct one martingale coupling $\pi^*$ whose conditional
terminal support is $\operatorname{supp}\nu$ for $\mu$-almost every $x$.
Fix a member $B$ of a countable Euclidean open basis with $\nu(B)>0$.
As $\pi$ ranges over martingale couplings, the measures
$A\mapsto\pi(A\times B)$ have densities $f_{\pi,B}$ relative to $\mu$.
The essential union of the sets $\{f_{\pi,B}>0\}$ is realized, modulo a
$\mu$-null set, by a countable subfamily: this follows by taking finite
unions with measures approaching the supremum of all such finite-union
measures. Its complement has zero $\mu$-measure, since otherwise
irreducibility would supply a coupling charging its product with $B$.
A positive countable mixture of the selected couplings, taken over all
basis members $B$, therefore has
$\pi_x^*(B)>0$ for every such $B$, outside one $\mu$-null set.
Its conditional supports are exactly $\operatorname{supp}\nu$.

We record a compact-set estimate. If $A\Subset I$, then
\begin{equation}\label{BF-eq:localintegralbound}
 \sup_A\psi\le\theta_A^{-1}\int\psi\,d\nu
\end{equation}
for some $\theta_A>0$ and every nonnegative convex $\psi$ finite on $I$.
Indeed, the support function of $\operatorname{conv}(\operatorname{supp}\nu)$
exceeds that of $A$ by a uniform positive amount. The measures of the
open halfspaces beyond the support function of $A$ have a positive
minimum over the unit sphere, by lower semicontinuity and compactness.
For a nonzero subgradient at $a\in A$, its supporting inequality gives
$\psi(y)\ge\psi(a)$ on the corresponding halfspace. Integration proves
\eqref{BF-eq:localintegralbound}. A zero subgradient gives a global
minimum and the same bound, with $\theta_A\le1$.

Suppose \eqref{BF-eq:quantitativejensen} failed. Positive homogeneity
would give normalized finite convex functions $\psi_n\ge0$ with
$\psi_n(m)=0$, $\sup_L\psi_n=1$, and Jensen gaps tending to zero.
Since $\operatorname{supp}\mu\subset L$, we would have
$\int\psi_n\,d\nu\le1+o(1)$. Equation~\eqref{BF-eq:localintegralbound}
then bounds these functions on every compact subset of $I$.
Interior subgradient bounds and a diagonal compactness argument give
local uniform convergence, along a subsequence, to a finite convex
$\psi\ge0$ on $I$, with $\psi(m)=0$ and $\sup_L\psi=1$.

Let $\bar\psi$ be its lower semicontinuous convex extension to
$\overline I$. For $y\in\overline I$ the radial limit from $m$ is this
extension. Convexity gives
\[
 \psi_n(m+r(y-m))\le r\psi_n(y),\qquad 0<r<1,
\]
so $\bar\psi(y)\le\liminf_n\psi_n(y)$. Fatou's lemma and uniform
convergence on $K$ imply
$\int\bar\psi\,d\nu\le\int\bar\psi\,d\mu<\infty$.
Conditional Jensen under $\pi^*$ gives the opposite inequality.
Choose a bounded measurable subgradient $p(x)\in\partial\psi(x)$ on
$K$; boundedness follows from $K\Subset I$. The nonnegative remainder
\[
 \bar\psi(y)-\psi(x)-p(x)\cdot(y-x)
\]
has zero integral under $\pi^*$. For almost every $x$ it therefore
vanishes $\pi_x^*$-almost everywhere. Its lower semicontinuity in $y$
and the full conditional support imply that it vanishes on all of
$\operatorname{supp}\nu$. Its affine contact set is closed and convex,
so $\bar\psi$ is affine on $I$. An affine function nonnegative on $I$
and zero at the interior point $m$ is identically zero. This contradicts
$\sup_L\psi=1$ and proves \eqref{BF-eq:quantitativejensen}.

Center the common mean. Choose $r>0$ with $K+3rB_2\Subset I$ and apply
\eqref{BF-eq:quantitativejensen} with $L=K+3rB_2$.
For $z\in K+2rB_2$, every subgradient has norm at most
$C_L J(\psi)/r$, where $J(\psi)=\int\psi\,d\nu-\int\psi\,d\mu$:
evaluate its supporting inequality a distance $r$ in its direction and
use $\psi\ge0$. Put $R=\sup_{x\in K}|x|$. Choose $s>0$ so that
$sR\le r$ and $sRC_L/r\le1$; if $R=0$ either restriction is vacuous.
Then
\[
 \int\psi((1+s)x)\,\mu(dx)-\int\psi(x)\,\mu(dx)
       \le \frac{sRC_L}{r}J(\psi)\le J(\psi).
\]
Subtracting a supporting affine function at the common mean does not
change these comparisons. They consequently hold for every finite
convex test, proving the first assertion in
\eqref{BF-eq:radialproduct}.

Set $\delta=s/(1+s)$. Pull a martingale coupling of the inflated initial
law and $\nu$ back to the original initial coordinate, and denote the
result by $\beta$. Its conditional terminal mean is
$(x-\delta m)/(1-\delta)$. Thus
$\delta\mu\otimes\nu+(1-\delta)\beta$ is a martingale coupling.
Conversely, subtracting a product component of mass $\delta$ from a
martingale coupling gives a nonnegative residual with exactly this
conditional mean. Conditional Jensen yields the inflated convex order,
which proves the asserted equivalence.

For the coercivity bound center both endpoints and the latent mean.
The residual coupling gives
$\mathbb E[Z\cdot X]\le(1-\delta)
\operatorname{MCov}(\mathcal L(Z),\nu)$.
Full affine span implies $\Sigma_\nu\succ0$, so $0<L_\nu<\infty$.
Put $e(z)=z/|z|$ for $z\ne0$, $e(0)=0$, and
$f(z)=e(z)-\mathbb E e(Z)$. Relative to
$\mathcal L(Z)\otimes\nu$, the density
\[
 1+\frac{f(z)\cdot\Sigma_\nu^{-1}y}{2L_\nu}
\]
is nonnegative and preserves both marginals. Its covariance is
$\mathbb E|Z|/(2L_\nu)$, because $\mathbb E Z=0$ and
$\int y(\Sigma_\nu^{-1}y)^\top\nu(dy)=I$.
This proves \eqref{BF-eq:Lonecoercivity}.
\end{proof}

The compactness step in \eqref{BF-eq:quantitativejensen} is also a
consequence of the tightness lemma for convex potentials in
Hasenbichler--Joseph--Loeper--Ob\l\'oj--Pammer
\cite[Lemma~3.9]{HJLOP}. The proof above gives the quantitative
normalization used in the inflation, product-component and coercivity
conclusions.

\begin{theorem}[Integrable attainment for measurable reference kernels]
\label{BF-thm:kernelattainment}
Under the endpoint hypotheses of Proposition~\ref{BF-prop:productcomponent},
let $x\mapsto q_x$ be any measurable probability kernel satisfying
\begin{equation}\label{BF-eq:kernelfirstmoment}
 \int\xi\,q_x(d\xi)=0\quad\text{for $\mu$-almost every $x$},
 \qquad M_1:=\int\!\int|\xi|q_x(d\xi)\mu(dx)<\infty.
\end{equation}
Put $m_1(x)=\int|\xi|q_x(d\xi)$. Then $V_{q_\cdot}$ attains its
minimum over $L^1(\sigma(X))$ at a centered latent variable $Z_*$.
There are constants $A_0,B_0<\infty$, depending only on the endpoints
and $M_1$, for which
\begin{equation}\label{BF-eq:kernelpointwise}
 |Z_*(x)|\le A_0+B_0m_1(x)\quad\mu\text{-almost everywhere}.
\end{equation}
The centered minimizers $Z_\lambda$ of
$V_{q_\cdot}(Z)+\lambda\|Z\|_2^2/2$ on $L^2(\sigma(X))$ satisfy the
same pointwise bound for every $\lambda>0$.
Consequently $m_1\in L^p(\mu)$ gives a minimizer in $L^p(\mu)$ for every
$1\le p\le\infty$. In particular a uniform conditional first moment
gives a bounded minimizer. Atomic, singular and discontinuously varying
reference kernels are included.
\end{theorem}

\begin{proof}
Center the endpoints and let $D=\sup_{y\in\operatorname{supp}\nu}|y|$.
The coupling representation of Lemma~\ref{BF-lem:subgradientplan} extends
to the fixed source law $\Lambda=\mathcal L(X,\Xi)$ with only
$\mathbb E|\Xi|<\infty$. Here is the required compactness detail.
The allocation set with fixed source and compact terminal marginal is
weakly compact. For every fixed $Z\in L^1(\mu)$ the cost
$(Z(X)+\Xi)\cdot Y$ is continuous on that set: approximate $Z$ in
$L^1(\mu)$ by bounded continuous functions and truncate $\Xi$, with
uniform error controlled by the fixed source first moment and $|Y|\le D$.
The conditional-mean images are weakly compact in $L^2(\mu)$, by the
same approximation against Hilbert test functions and their uniform
boundedness. The active-face support-function argument in the lemma
therefore applies and represents every Hilbert subgradient by an
optimal allocation as
\begin{equation}\label{BF-eq:kernelsubgradient}
 g(X)=\mathbb E_\Gamma[Y\mid X]-X.
\end{equation}
The fixed endpoint means give $\mathbb Eg=0$ and translation invariance.
The functional is finite and convex, and
\begin{equation}\label{BF-eq:kernelLonecontinuity}
 |V_{q_\cdot}(Z)-V_{q_\cdot}(Z')|
       \le(D+\|X\|_\infty)\mathbb E|Z-Z'|.
\end{equation}
Thus it is continuous on $L^1$ and on $L^2$.

Given a coupling of $Z$ and $Y$, conditionally sample $Y$ from $Z(X)$,
independently of $\Xi$ given $X$. Conditional centering makes its noise
covariance zero. Hence $V_{q_\cdot}(Z)\ge V_0(Z)$, and
\eqref{BF-eq:Lonecoercivity} yields
\begin{equation}\label{BF-eq:kernelcoercivity}
 V_{q_\cdot}(Z)\ge c_0\mathbb E|Z|
 \quad\text{on the centered latent space},\qquad
 V_{q_\cdot}(0)\le DM_1.
\end{equation}
For $\lambda>0$, weak lower semicontinuity and quadratic coercivity
give a unique centered Hilbert minimizer $Z_\lambda$. Its optimality
condition gives an allocation $\Gamma_\lambda$ with
$g_\lambda=-\lambda Z_\lambda$.
Comparison with zero and \eqref{BF-eq:kernelcoercivity} imply
\begin{equation}\label{BF-eq:regularizedLone}
 \mathbb E|Z_\lambda|\le C_1:=DM_1/c_0.
\end{equation}

We establish a pointwise inward inequality using only the conditional
first moment. Let $Z$ be centered and let $g$ have the allocation
representation \eqref{BF-eq:kernelsubgradient}. An optimal transport
potential $v$ is globally $D$-Lipschitz, because its supporting slopes
can be chosen in the terminal convex hull. Normalize $v(0)=0$ and put
$\psi=v^*\ge0$. For $W=Z+\Xi$, Fenchel equality, Jensen's inequality
and $\mathbb EW=0$ give
\[
 0\le\int\psi\,d\nu
   =\mathbb E[W\cdot Y]-\mathbb Ev(W)
   \le D(\mathbb E|Z|+M_1).
\]
Fenchel equality makes $\psi$ finite $\nu$-almost everywhere, so
convexity puts $I$ inside its effective domain.
Choose $\eta>0$ with $K+2\eta B_2\Subset I$. The compact halfspace
estimate gives $\theta>0$ such that
$\sup_{K+\eta B_2}\psi\le D(\mathbb E|Z|+M_1)/\theta$.
For $u_x(z)=\int v(z+\xi)q_x(d\xi)$, Fenchel's inequality and
conditional centering give
\[
 u_x(z)-x\cdot z\ge\eta|z|-D(\mathbb E|Z|+M_1)/\theta,
 \qquad u_x(0)\le Dm_1(x).
\]
Conditioning the transport subgradient inequality proves
\begin{equation}\label{BF-eq:kernelinward}
 Z(x)\cdot g(x)\ge\eta|Z(x)|-
          \frac{D(\mathbb E|Z|+M_1)}{\theta}-Dm_1(x).
\end{equation}
At the regularized minimizer this yields
\begin{equation}\label{BF-eq:regularizedenvelope}
 \lambda|Z_\lambda(x)|^2+\eta|Z_\lambda(x)|
     \le C_0+Dm_1(x),\qquad C_0=D(C_1+M_1)/\theta.
\end{equation}
Thus every $Z_\lambda$ is dominated by the fixed integrable envelope
$A_0+B_0m_1$, with $A_0=C_0/\eta$ and $B_0=D/\eta$.

Choose a sequence $\lambda_n\downarrow0$. Dunford--Pettis compactness
and weak sequential compactness give a subsequence converging weakly in
$L^1$ to a centered $Z_*$. The set defined by the envelope is norm closed
and convex in $L^1$, hence weakly closed, so
\eqref{BF-eq:kernelpointwise} passes to the limit.
Write $v_*=\inf_{L^1}V_{q_\cdot}$, where centering does not change the
infimum. For every bounded centered $Z$, minimality gives
\[
 v_*\le V_{q_\cdot}(Z_{\lambda_n})
       \le V_{q_\cdot}(Z)+\tfrac12\lambda_n\|Z\|_2^2.
\]
Bounded truncations, centering and \eqref{BF-eq:kernelLonecontinuity}
show that the bounded and $L^1$ infima coincide. Thus
$V_{q_\cdot}(Z_{\lambda_n})\to v_*$.
A continuous convex functional is weakly lower semicontinuous on $L^1$;
therefore $V_{q_\cdot}(Z_*)=v_*$. The pointwise envelope gives the
claimed $L^p$ inheritance.

We also record the primal limit for the next corollary. The envelope
implies $\lambda_n|Z_{\lambda_n}(x)|^2\to0$ almost everywhere, while
\eqref{BF-eq:regularizedenvelope} dominates it by the integrable function
$C_0+Dm_1(x)$. Hence
\begin{equation}\label{BF-eq:regularizedquadraticvanishes}
 \lambda_n\|Z_{\lambda_n}\|_2^2\longrightarrow0.
\end{equation}
The allocations $\Gamma_{\lambda_n}$ have fixed $(X,\Xi)$ marginal and
compact terminal support, so a further subsequence converges weakly to
$\Gamma_*$. For every bounded continuous $h$,
\[
 \left|\mathbb E_{\Gamma_{\lambda_n}}
       [h(X)\cdot(Y-X)]\right|
  =\lambda_n|\mathbb E[h(X)\cdot Z_{\lambda_n}]|
  \le\lambda_n\|h\|_\infty C_1\longrightarrow0.
\]
The bounded endpoint variables allow passage to the limit, and these
tests characterize the martingale constraint. The objective
$\mathbb E[\Xi\cdot Y]$ also passes to the limit, by the fixed integrable
noise tails and bounded $Y$. Finally,
\[
 \mathbb E_{\Gamma_{\lambda_n}}[\Xi\cdot Y]
    =V_{q_\cdot}(Z_{\lambda_n})
                         +\lambda_n\|Z_{\lambda_n}\|_2^2
    \longrightarrow v_*.
\]
Thus $\Gamma_*$ is a feasible martingale allocation of value $v_*$.
No passage to a limit in $Z_{\lambda_n}Y$ is required.
\end{proof}

\begin{corollary}[Common potential for measurable first-moment references]
\label{BF-cor:kernelcommonpotential}
Under the hypotheses of Theorem~\ref{BF-thm:kernelattainment}, let
$\Lambda=\mathcal L(X,\Xi)$ and let $\mathcal P_\Lambda$ consist of all
lifted allocations with $(X,\Xi)\sim\Lambda$, $Y\sim\nu$, and
$\mathbb E[Y\mid X]=X$. Then
\begin{equation}\label{BF-eq:kernelduality}
 \max_{\Gamma\in\mathcal P_\Lambda}\mathbb E_\Gamma[\Xi\cdot Y]
  =\min_{Z\in L^1(\sigma(X))}V_{q_\cdot}(Z)
  =V_{q_\cdot}(Z_*).
\end{equation}
There is one globally finite $D$-Lipschitz convex function $v$, with
$D=\sup_{y\in\operatorname{supp}\nu}|y|$, such that a feasible lifted
allocation $\Gamma$ is covariance-optimal if and only if
\begin{equation}\label{BF-eq:kernelcommonpotential}
 Y\in\partial v(Z_*(X)+\Xi)\quad\Gamma\text{-almost surely}.
\end{equation}
Thus the same integrable shift and potential represent every optimizer.
If, for $\mu$-almost every $x$, $q_x$ gives zero mass to every Borel
set of Hausdorff dimension at most $d-1$, the optimal lifted allocation
is unique and its terminal coordinate is $Y=\nabla v(Z_*(X)+\Xi)$.
Absolute continuity of the kernels is sufficient for this condition.
\end{corollary}

\begin{proof}
For any feasible $\Gamma$ and any $Z\in L^1(\mu)$, the martingale
constraint gives
\[
 \mathbb E_\Gamma[\Xi\cdot Y]
  =\mathbb E_\Gamma[(Z+\Xi)\cdot Y]-\mathbb E[Z\cdot X]
  \le V_{q_\cdot}(Z).
\]
The minimizing $Z_*$ and the primal limit $\Gamma_*$ in the preceding
proof attain equality, which proves \eqref{BF-eq:kernelduality}.
In particular, the projection of $\Gamma_*$ to $(Z_*+\Xi,Y)$ is an
optimal covariance transport.
Choose its globally finite $D$-Lipschitz convex potential $v$, normalize
$v(0)=0$, and put $\psi=v^*$. Both $v(Z_*+\Xi)$ and $\psi(Y)$ are
integrable, by Fenchel equality and the first moment of $Z_*+\Xi$.
For every feasible allocation,
\[
 \mathbb E_\Gamma
 [v(Z_*+\Xi)+\psi(Y)-(Z_*+\Xi)\cdot Y]
    =V_{q_\cdot}(Z_*)-\mathbb E_\Gamma[\Xi\cdot Y].
\]
The integrand is nonnegative. Optimality is therefore equivalent to its
almost sure vanishing, precisely \eqref{BF-eq:kernelcommonpotential}.
The potential is fixed throughout. The nondifferentiability set of a
finite convex function has Hausdorff dimension at most $d-1$. Under the
stated null-set condition, each translated reference gives that set zero
mass. The terminal coordinate is therefore uniquely determined by the
gradient, proving the last assertion.
\end{proof}

\begin{remark}[Conditional means and the full integrable scope]
Conditional centering is a normalization for the attainment and
common-potential results. For arbitrary reference kernels with
$\mathbb E|\Xi|<\infty$, put $b(X)=\mathbb E[\Xi\mid X]$ and
$\Xi'=\Xi-b(X)$. If $\mu$ and $\nu$ are centered, then
\[
 V_{q_\cdot}(Z)
   =V_{q'_\cdot}(Z+b)+\mathbb E[b(X)\cdot X].
\]
The centered kernels satisfy
$\mathbb E[|\Xi'|\mid X]\le2m_1(X)$.
Applying the theorem and translating the latent mean back gives a
minimizer of the original functional with a bound of the form
$A+Bm_1(X)$. The feasible primal values differ by the same constant,
because the martingale constraint gives
$\mathbb E[b(X)\cdot Y]=\mathbb E[b(X)\cdot X]$.
Thus the attainment, common-potential and $L^p$-inheritance statements
hold for every measurable reference family with a finite global first
moment.
\end{remark}

\begin{example}[Sharp latent integrability on fixed compact endpoints]
\label{BF-ex:kernelintegrability}
Let $0<a<1$, let $\mu$ be uniform on $[-a,a]$, and put
$\nu=(\delta_{-1}+\delta_1)/2$. Let $s:[-a,a]\to[1,\infty)$ be even,
measurable and integrable, and take
$q_x=\operatorname{Unif}[-s(x),s(x)]$.
The conditional first moment is $m_1(x)=s(x)/2$.
The unique centered integrable minimizer is
\[
 Z_*(x)=s(x)x,
 \qquad v(w)=|w|,
 \qquad Y=\operatorname{sign}(Z_*(X)+\Xi).
\]
Its optimal value is
$\frac12\mathbb E[s(X)(1-X^2)]$.
For
\[
 s(x)=1+(a-|x|)^{-\gamma},\qquad 0<\gamma<1,
\]
with arbitrary finite values assigned at the two endpoints,
$Z_*\in L^p$ if and only if $\gamma p<1$ for every finite $p\ge1$,
and $Z_*$ is unbounded. Its integrability is exactly that of $m_1$.
In particular $1/2\le\gamma<1$ gives no $L^2$ minimizer, although the
endpoints are fixed and compact and every reference kernel is
absolutely continuous.
\end{example}
\begin{proof}
The endpoint pair is irreducible: its unique martingale kernel assigns
probabilities $(1+x)/2$ and $(1-x)/2$ to the two terminal points, each
bounded below by $(1-a)/2$.
Since $|x|<1$,
$\mathbb E[\operatorname{sign}(s(x)x+\Xi)\mid X=x]=x$.
Thus the displayed terminal variable has the required marginal and
martingale mean. It is the gradient of $|\cdot|$ at $Z_*+\Xi$, so
Fenchel's inequality gives simultaneous primal and dual optimality.
Direct integration gives
$\mathbb E[\Xi Y\mid X=x]=s(x)(1-x^2)/2$.

For any other integrable minimizer $Z$, the same primal optimizer is
covariance-optimal for $Z(X)+\Xi$. Its source law is absolutely
continuous. Every monotone transport from that law to $\nu$ is a
threshold map $Y=\operatorname{sign}(Z(X)+\Xi-c)$ for a finite median
$c$. The conditional mean lies strictly between $-1$ and $1$, so this
threshold lies inside every conditional interval almost everywhere.
Conditional integration forces $Z(x)-c=s(x)x$.
Centering and evenness of $s$ give $c=0$.
For the power example, $|x|$ is bounded away from zero near each
endpoint. Consequently both $|Z_*|^p$ and $m_1^p$ have the same
integrability threshold as $(a-|x|)^{-\gamma p}$, proving every stated
claim.
\end{proof}

For $1/2\le\gamma<1$ in Example~\ref{BF-ex:kernelintegrability},
Theorem~\ref{BF-thm:fullkernelcalibration} still gives convergence of
the complete conditional terminal laws from every $L^2$ start.
The latent $L^2$ norm tends to infinity: a bounded subsequence, together
with convergence of the energy to its infimum, would have a weak
Hilbert limit attaining that infimum, contrary to the example.
The growth is nevertheless $o(\sqrt t)$, and the corresponding proximal
statement uses cumulative time.

\begin{theorem}[Quantitative calibration of reference kernels]
\label{BF-thm:kernelflow}
Under the endpoint and kernel hypotheses of
Theorem~\ref{BF-thm:kernelattainment}, assume $m_1(x)\le M<\infty$
almost everywhere, and suppose additionally that
\begin{equation}\label{BF-eq:kernelconditions}
 q_x(d\xi)\ge g_*(\xi)\,d\xi
 \quad\text{for $\mu$-almost every $x$,}
\end{equation}
where $g_*$ is continuous and strictly positive on $\mathbb R^d$.
Then the normalized minimizer is unique among all $L^2$ latent variables.
The subgradient flow from every bounded start converges exponentially
in $L^2$, with energy exponent twice the latent exponent. Every $L^2$
start converges strongly. The pointwise tail erosion, all three sharp
moment powers, and the unconstrained proximal conclusions of
Sections~\ref{BF-sec:allinitial} and~\ref{BF-sec:unprojected} hold for
this functional. References may have an arbitrary singular remainder.
Under the Hausdorff-null condition in
Corollary~\ref{BF-cor:kernelcommonpotential}, the functional is
continuously Fr\'echet differentiable and the flow is its gradient flow.
\end{theorem}

\begin{proof}
The uniform conditional moment bound and
Theorem~\ref{BF-thm:kernelattainment} supply a bounded minimizer.
For $|Z|\le R$, the joint law of $(X,W)$, $W=Z(X)+\Xi$, dominates
$\mu(dx)g_*(w-Z(x))\,dw$. Hence the posterior-covariance inequality
of Lemma~\ref{BF-lem:posterior} applies on the absolutely continuous
part of the source with the same $m_R$ and smooth minorant $\eta_R$;
the remaining contribution is nonnegative. Its disintegration proof
uses this domination and does not require independence.

The normalized optimal potentials are globally $D$-Lipschitz and form
a compact family for local uniform convergence. The source laws are
precompact in $W_1$, since bounded shifts of the fixed integrable
variable $\Xi$ have uniformly integrable first moments. Every limiting
source retains the positive density minorant. Covariance values and
optimal plans are stable under this $W_1$ convergence with bounded
targets, and their limits are supported on the subdifferential of the
limiting potential. Consequently the matrix $\int\eta_R D^2v$ is continuous and
positive definite on the compact family, as in
Lemma~\ref{BF-lem:positiveK}; its proof uses $|\nabla v|\le D$ in
place of the second-moment estimate.

The entropy second variation of Lemma~\ref{BF-lem:softHessian} also
holds: conditioned on $W$, the auxiliary terminal label is independent
of the latent perturbation. Finite target approximation therefore gives
a positive curvature modulus on every bounded latent region.

Nonexpansiveness relative to the bounded minimizer gives a common
$L^2$ bound, hence a common first-moment bound, along every bounded-start
trajectory. Equation~\eqref{BF-eq:kernelinward} proves bounded confinement
and the same linear pointwise tail erosion as before. Strong convexity
on the confined region gives the exponential estimates. Centered
bounded truncations of an arbitrary $L^2$ start converge in $L^2$;
nonexpansiveness and bounded-start convergence give convergence of the
original trajectory to the same minimizer. Restarting and the tail
estimates prove the moment conclusions. The proximal proof uses the
same pointwise inward inequality. If another normalized $L^2$ minimizer
existed, its stationary flow would converge to the bounded minimizer;
thus they coincide.

Finally, under the stated Hausdorff-null condition, every shifted
source law gives zero mass to the nondifferentiability set of every
finite convex potential. The optimal allocation is then the unique
gradient transport. If $Z_n\to Z$ in $L^2$, their sources converge in
$W_1$ on the fixed underlying coupling. Uniqueness of the limiting
transport and stability of optimal plans imply convergence in probability
of the corresponding terminal outputs. Those outputs are uniformly
bounded, so convergence holds in $L^2$. Conditional expectation in
\eqref{BF-eq:kernelsubgradient} gives norm continuity of the gradient.
The unique-maximizer directional derivative and this continuity prove
continuous Fr\'echet differentiability.
\end{proof}

\begin{remark}[Prior scope and normalization]
Marini introduced the multidimensional state-dependent reference problem
and proved existence and subsequential potential convergence under
compact endpoints, strict interior initial support, absolutely continuous
reference kernels and $W_1$ continuity in the initial state
\cite[Theorem~4.3 and Proposition~4.2]{Marini2026}.
His kernels have mean $x$. In the present normalization they are
$\widehat q_x=(\xi\mapsto x+\xi)_\#q_x$, and his latent shift $a(x)$
corresponds to $Z(x)=a(x)+x$. His Remark~5.9 gives a scalar
linear-convergence statement under stronger density assumptions.
Theorem~\ref{BF-thm:kernelattainment} proves integrable attainment and
sharp conditional-moment inheritance for measurable kernels with only
a finite global first moment, including atomic kernels. A uniform
conditional first moment gives bounded attainment. Theorem~\ref{BF-thm:kernelflow} supplies the quantitative
multidimensional Hilbert-flow and proximal conclusions under the common
positive-component condition. An integrable conditional reference mean can be absorbed for the
attainment theorem, changing the objective by a fixed marginal constant.
A bounded mean also preserves the Hilbert and bounded-latent flow classes.
\end{remark}

\subsection{Quantitative perturbation of measurable reference kernels}
\label{BF-sec:kernelperturbation}
The first-moment formulation permits a purely atomic approximation to a
regular reference kernel. A positive component is needed only for the
reference at which a quantitative comparison is made. The approximating
kernel may vary discontinuously with the initial state.

Work in centered endpoint coordinates under
Proposition~\ref{BF-prop:productcomponent}, and put
$D=\sup\{|y|:y\in\operatorname{supp}\nu\}$.
For two measurable centered kernels $q^0_x,q^1_x$, define
\[
 \Delta_1(q^0_\cdot,q^1_\cdot)
   =\int W_1(q^0_x,q^1_x)\,\mu(dx).
\]
This distance compares references at the same initial state.

\begin{theorem}[First-moment perturbation of calibration]
\label{BF-thm:kernelperturbation}
Suppose both kernels satisfy
\[
 \int|\xi|\,q^i_x(d\xi)\le M\quad\text{for $\mu$-almost every $x$},
 \qquad i=0,1,
\]
and suppose only the baseline kernel satisfies
$q^0_x(d\xi)\ge g_*(\xi)\,d\xi$, where $g_*$ is continuous and
strictly positive. Write $F_i=V_{q^i_\cdot}$ and
$\delta=\Delta_1(q^0_\cdot,q^1_\cdot)$. Then
\begin{equation}\label{BF-eq:kerneluniformvalue}
 |F_0(Z)-F_1(Z)|\le D\delta
 \quad\text{for every }Z\in L^1(\sigma(X)).
\end{equation}

Fix $R_0<\infty$. There is a radius $R$, depending only on the
endpoints, $M$ and $R_0$, whose centered $L^\infty$ ball contains every
centered $L^2$ minimizer and every subgradient-flow trajectory started at a centered latent variable
bounded by $R_0$, for either kernel. There is a common constant
$\kappa>0$, depending only on these data and $g_*$, for which $F_0$ is
$\kappa$-strongly convex on the centered $L^\infty$ ball of radius $R$.
It is uniform over all baseline kernels with the same moment bound and
the same positive component. Uniform integrability of the reference
family is not required.

Let $Z_*^0$ be the centered minimizer of $F_0$, and let $Z_*^1$ be any
centered $L^2$ minimizer of $F_1$. Then
\begin{equation}\label{BF-eq:kernelminimizerperturbation}
 \|Z_*^0-Z_*^1\|_2^2\le\frac{4D\delta}{\kappa}.
\end{equation}
For centered bounded-start flows $Z_t^i$ of $F_i$, put
$d(t)=\|Z_t^0-Z_t^1\|_2$. They satisfy
\begin{equation}\label{BF-eq:kernelflowperturbation}
 d(t)^2\le e^{-\kappa t}d(0)^2+
       \frac{4D\delta}{\kappa}(1-e^{-\kappa t}).
\end{equation}
For exact unconstrained proximal iterations with the same positive
steps $h_j$, put $d_n=\|Z_n^0-Z_n^1\|_2$ and
$a_n=\prod_{j<n}(1+\kappa h_j)^{-1}$. Then
\begin{equation}\label{BF-eq:kernelproxperturbation}
 d_n^2\le a_n d_0^2+\frac{4D\delta}{\kappa}(1-a_n).
\end{equation}
If the second kernel also dominates $g_*(\xi)\,d\xi$, every bound
\eqref{BF-eq:kernelminimizerperturbation}--\eqref{BF-eq:kernelproxperturbation}
improves by replacing $\kappa$ there by $2\kappa$.
\end{theorem}

\begin{proof}
Choose a measurable family of optimal $W_1$ couplings of $q_x^0,q_x^1$.
Using it conditionally on $X$ gives
\[
 W_1\bigl(\mathcal L(Z+\Xi_0),\mathcal L(Z+\Xi_1)\bigr)\le\delta.
\]
For a target in $B_D$, gluing an optimal covariance coupling to a
$W_1$ coupling of the source shows that maximal covariance changes by
at most $D$ times the source distance. The linear term in the latent
functional is unchanged. This proves
\eqref{BF-eq:kerneluniformvalue}, including for integrable latent
variables.

We first make the uniformity of the bounded region explicit. Retain
$c_0,\eta,\theta$ from
\eqref{BF-eq:kernelcoercivity}--\eqref{BF-eq:kernelinward}, and set
\[
 C(A)=\frac{D(A+M)}{\theta}+DM,
 \qquad R_* =\frac{C(DM/c_0)}{\eta}.
\]
Every centered $L^2$ minimizer has energy at most $DM$ and therefore
first moment at most $DM/c_0$. Apply the inward inequality to its zero
subgradient. This gives the pointwise bound $|Z_*|\le R_*$ for every
such minimizer, including all the possibly nonunique minimizers of
$F_1$.

Nonexpansiveness relative to a bounded minimizer gives
$\mathbb E|Z_t|\le R_0+2R_*$ along every trajectory under consideration.
Consequently one may take
\[
 R=\max\left\{R_0,R_*,\frac{2C(R_0+2R_*)}{\eta}\right\}.
\]
Indeed \eqref{BF-eq:kernelinward} makes the pointwise radial derivative
nonpositive outside this ball. For a proximal step, its optimality
condition and the same inequality give the corresponding pointwise
inward bound. Resolvent nonexpansiveness supplies the same first-moment
bound at all preceding steps. This proves uniform confinement without
any positivity assumption on $q^1_x$.

For uniform curvature, consider all centered baseline kernels with the
stated moment bound and positive component, together with all latent
variables bounded by $R$. Their noisy source laws have first moments
at most $R+M$, so they are uniformly tight. They also dominate the
fixed positive density
\[
 m_R(w)=\inf_{|z|\le R}g_*(w-z).
\]
Normalize all optimal transport potentials by $v(0)=0$. They are
globally $D$-Lipschitz. From any sequence one can therefore extract a
locally uniform limit $v$, a weak limit of the source laws, and a weak
limit of the joint optimal plans. The limiting source has finite first
moment by Fatou and still dominates $m_R(w)\,dw$. Closedness of
subgradient graphs places the limiting joint plan on $\partial v$ and
retains terminal marginal $\nu$.

Choose the smooth positive minorant $\eta_R\le m_R$ as in
Lemma~\ref{BF-lem:minorant}. Integration by parts gives
\[
 K_R(v)=\int\eta_R D^2v
       =-\int\nabla v\,(\nabla\eta_R)^{\mathsf T}.
\]
The global gradient bound and $\nabla\eta_R\in L^1$ make this matrix
continuous under the preceding local convergence. If it had a zero
direction, the convex potential would have a constant directional
slope everywhere. Every subgradient image, and hence $\nu$, would then
lie in one affine hyperplane. Full affine span excludes this. The
compactness argument gives a uniform positive lower eigenvalue.

The posterior-covariance minorization on the absolutely continuous
part of the noisy observation and the entropy second variation now
give the uniform strong-convexity constant, as in
Theorem~\ref{BF-thm:kernelflow}. Singular parts contribute nonnegative
terms. For a general compact target, finite cell quantization gives
target couplings of uniformly vanishing distance; its covariance error
is bounded by that distance times $R+M$. Thus this limiting step also
uses only the common first-moment bound. The argument uses tightness
and closed subgradient graphs, rather than convergence of reference
first moments.

Strong convexity of $F_0$ at its minimizer and minimality for $F_1$
give
\[
 \frac\kappa2\|Z_*^1-Z_*^0\|_2^2
 \le F_0(Z_*^1)-F_0(Z_*^0)\le2D\delta.
\]
This proves \eqref{BF-eq:kernelminimizerperturbation}.

For any $g_i\in\partial F_i(Z_i)$ in the common region, strong
convexity of $F_0$ and convexity of $F_1$ yield
\begin{align*}
 \langle g_0-g_1,Z_0-Z_1\rangle
 &\ge F_0(Z_0)-F_0(Z_1)+F_1(Z_1)-F_1(Z_0)
           +\frac\kappa2\|Z_0-Z_1\|_2^2\\
 &\ge\frac\kappa2\|Z_0-Z_1\|_2^2-2D\delta.
\end{align*}
Along the flows this gives
$(d^2)'\le-\kappa d^2+4D\delta$ almost everywhere. Integration proves
\eqref{BF-eq:kernelflowperturbation}. At a proximal step write
$D_{n-1}=D_n+h_{n-1}(g_n^0-g_n^1)$, where
$D_n=Z_n^0-Z_n^1$. Expanding its square gives
\[
 d_{n-1}^2\ge(1+\kappa h_{n-1})d_n^2-4D\delta h_{n-1}.
\]
Iteration proves \eqref{BF-eq:kernelproxperturbation}. If both
functionals have curvature $\kappa$, their two curvature terms add.
The preceding calculations then replace $\kappa$ by $2\kappa$ in all
three estimates.
\end{proof}

\begin{corollary}[Calibration by atomic reference approximation]
\label{BF-cor:kernelatomicapproximation}
Let $q_\cdot$ be a baseline kernel of
Theorem~\ref{BF-thm:kernelperturbation}, and let $q^n_\cdot$ be any
measurable centered kernels with a common conditional first-moment
bound and
$\Delta_1(q^n_\cdot,q_\cdot)\to0$.
Every choice of centered minimizers for the approximating functionals
converges in $L^2$ to the baseline minimizer. The approximating kernels
may be purely atomic.

More generally, let their initial latent variables have a common
$L^\infty$ bound. If $t_n\to\infty$, the approximating subgradient
flows evaluated at $t_n$ converge in $L^2$ to the baseline minimizer.
The same conclusion holds for exact proximal iterations whose
cumulative step times tend to infinity. All latent means are normalized
to zero.
\end{corollary}
\begin{proof}
Use \eqref{BF-eq:kernelminimizerperturbation} for minimizers. For the
flow comparison take the baseline trajectory to be its constant
minimizer in \eqref{BF-eq:kernelflowperturbation}. The common initial
bound controls the initial distances, and both terms on the right
tend to zero. The proximal argument uses
\eqref{BF-eq:kernelproxperturbation}. For positive steps,
\[
 1+\kappa\sum_{j<n}h_j\le\prod_{j<n}(1+\kappa h_j),
\]
so divergent cumulative step time forces the product factor to vanish.
These comparisons do not require convergence of an approximating
flow to its own minimizer.
\end{proof}

\begin{corollary}[Convergence of the complete conditional terminal laws]
\label{BF-cor:kerneloutputapproximation}
In Corollary~\ref{BF-cor:kernelatomicapproximation}, assume in addition
that the baseline kernel $q_x$ is absolutely continuous for
$\mu$-almost every $x$. Let $Z_*$ be its centered minimizing shift,
let $v_*$ be its common potential, and put
\[
 Y_* =\nabla v_*(Z_*(X)+\Xi),\qquad
 \pi_x^*=\mathcal L(Y_*\mid X=x).
\]
Suppose $Z_n\to Z_*$ in $L^1(\mu)$. For each $n$, take any
covariance-optimal allocation from
$Z_n(X)+\Xi_n$, with $\mathcal L(\Xi_n\mid X=x)=q_x^n$, to the
unchanged terminal law $\nu$. Denote its terminal variable by $Y_n$
and its conditional laws by $\pi_x^n$. Then
\begin{equation}\label{BF-eq:kerneloutputapproximation}
 \int W_2^2(\pi_x^n,\pi_x^*)\,\mu(dx)\longrightarrow0,
 \qquad
 \|\mathbb E[Y_n\mid X]-X\|_2\longrightarrow0.
\end{equation}
In particular, the atomic minimizers, long-time approximate flows and
proximal iterations of the preceding corollary calibrate the complete
conditional martingale laws. Both endpoint marginals are exact
throughout the approximation. The assertion uses first-moment
convergence of the references and does not require their second moments.
\end{corollary}
\begin{proof}
Couple $\Xi_n$ and $\Xi$ optimally in $W_1$, conditionally on $X$,
and glue the given optimal allocation to this coupling. All these
couplings can be realized over a common $(X,\Xi)$ by conditional
disintegration. Then
\[
 \mathbb E|\Xi_n-\Xi|\to0,\qquad
 W_n=Z_n(X)+\Xi_n\longrightarrow
 W=Z_*(X)+\Xi\quad\text{in }L^1.
\]
The baseline noisy source is absolutely continuous. Its optimal
covariance transport to $\nu$ is the unique gradient
$T=\nabla v_*$: the integrable Fenchel certificate from
Corollary~\ref{BF-cor:kernelcommonpotential} places every optimal plan
on $\partial v_*$, and differentiability almost everywhere makes that
subdifferential a single vector at the source almost surely.

Normalize the optimal potentials for the approximating allocations at
zero. Their global $D$-Lipschitz bound gives local compactness. Every
subsequential weak limit of $(W_n,Y_n)$ has first marginal
$\mathcal L(W)$ and second marginal $\nu$, and closed subgradient
graphs retain optimality. Equivalently, optimal values are continuous
under the preceding $W_1$ convergence because the target is bounded.
The unique possible limiting plan is therefore $(W,T(W))$.

Restrict the measurable map $T$ to compact Lusin sets. Since $W_n\to W$
in probability, convergence of the graph laws implies
$Y_n\to T(W)$ in probability on the common realization. The bound
$|Y_n|,|T(W)|\le D$ upgrades this to $L^2$ convergence.
Conditioning this coupling on $X$ proves the first assertion in
\eqref{BF-eq:kerneloutputapproximation}; conditional Jensen and
$\mathbb E[Y_*\mid X]=X$ prove the second.
\end{proof}

\begin{example}[A reference with infinite second moment]
\label{BF-ex:kernelPone}
Let
\[
 \mu=\tfrac12(\delta_{-1/4}+\delta_{1/4}),\qquad
 \nu=\tfrac14\delta_{-1}+\tfrac12\delta_0+\tfrac14\delta_1,
 \qquad q_{-1/4}=N(0,1),\quad q_{1/4}=t_{3/2},
\]
where $t_{3/2}$ is the centered Student distribution with $3/2$ degrees
of freedom. The joint matrix with rows $(3/16,1/4,1/16)$ and
$(1/16,1/4,3/16)$ is a strictly positive martingale coupling of the
endpoints. Thus the pair is irreducible and has strict interior initial
support. The two reference densities have a continuous strictly positive
minimum. They have finite first moments, while the second reference
has infinite variance. Theorems~\ref{BF-thm:kernelattainment}
and~\ref{BF-thm:kernelflow} therefore apply.

Write $Z(-1/4)=-z$ and $Z(1/4)=z$. If $a(z),b(z)$ are the lower
and upper quartiles of
\[
 w\longmapsto\tfrac12\Phi(w+z)+\tfrac12F_{3/2}(w-z),
\]
where $F_{3/2}$ is the Student distribution function, then the exact flow is
\[
 \dot z=-\bigl\{1-F_{3/2}(b(z)-z)-F_{3/2}(a(z)-z)-1/4\bigr\}.
\]
Its equilibrium is approximately $0.52926419$. The numerical curves in
Figure~\ref{BF-fig:kernelPone} illustrate the convergence proved above.
\end{example}
\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{Bass-kernel-first-moment.pdf}
\caption{A state-dependent reference with a finite first moment and
infinite second moment. The left panel shows the common positive density
component. The right panel integrates the exact scalar equation in
Example~\ref{BF-ex:kernelPone}; the exponential conclusion follows from
Theorem~\ref{BF-thm:kernelflow}.}
\label{BF-fig:kernelPone}
\end{figure}

\section{Simultaneous perturbation of the data}\label{BF-sec:perturbation}
The September all-marginal stability theorem has a separate qualitative scope: under compact initial support, full terminal affine span and an exact positive product component, both endpoint laws and the reference may vary in $W_2$. If the limiting reference is absolutely continuous, every asymptotically optimal martingale kernel converges in adapted $W_2$, even for atomic reference approximants. The complete argument is reproduced in \cite[Section~7]{QBSFocused}. The estimates in this section additionally control latent variables quantitatively on the stated common bounded regions.

The positive-component hypothesis permits atomic reference approximations with a fixed amount of positive noise. The next consequence records a class for which one curvature modulus works throughout.

\begin{corollary}[Gaussian contamination]\label{BF-cor:contamination}
Fix $a_*>0$, a $W_2$-compact family $\mathcal R\subset\mathcal P_2(\R^d)$ and a $W_2$-compact family $\mathcal N$ of full-span targets. For
\[
 q=a\gamma_d+(1-a)r,\qquad a\in[a_*,1],\quad r\in\mathcal R,
\]
Theorem~\ref{BF-thm:maincurvature} has a common positive modulus on each bounded fixed-mean slice, uniformly over $q$ and $\nu\in\mathcal N$.
\end{corollary}
\begin{proof}
The noise family is $W_2$ compact and dominates $a_*\varphi(w)\,dw$, where $\varphi$ is the standard Gaussian density. Apply Theorem~\ref{BF-thm:maincurvature}.
\end{proof}

On a common probability space, use $\mathsf K_{R,m}$ from \eqref{BF-eq:boundedset}.
Assume this set is nonempty. For $i=0,1$ consider
$V_i(Z)=F_{\nu_i,q_i}(Z)-\E[Z\cdot X_i]$, where $X_i\in L^2$. Neither the existence of a martingale coupling nor convex order is required for this constrained minimization.

\begin{theorem}[Joint perturbation estimate]\label{BF-thm:perturbation}
Suppose the two functionals have a common strong-convexity modulus $\kappa>0$ on $\mathsf K_{R,m}$. Let $Z_i$ be their constrained minimizers and set
\begin{align*}
 A&=\|X_1-X_0\|_2, & M_\nu&=\max_i\sqrt{m_2(\nu_i)}, & M_q&=\max_i\sqrt{m_2(q_i)},\\
 \Delta&=M_\nu W_2(q_0,q_1)+(R+M_q)W_2(\nu_0,\nu_1).
\end{align*}
Then the minimizers exist uniquely and
\begin{equation}\label{BF-eq:jointstability}
 \|Z_1-Z_0\|_2
 \le\frac{A+\sqrt{A^2+8\kappa\Delta}}{2\kappa}.
\end{equation}
Theorem~\ref{BF-thm:maincurvature} supplies a common $\kappa$ for simultaneous variations in the compact noise and target families specified there.
\end{theorem}
\begin{proof}
The set in \eqref{BF-eq:boundedset} is closed, bounded and convex in the Hilbert space. Each $V_i$ is continuous and convex, hence weakly lower semicontinuous; weak compactness gives existence, and strong convexity gives uniqueness.

Gluing a covariance coupling to a Wasserstein coupling of the changed marginal yields
\[
 |\MCov(p,q)-\MCov(p,q')|\le\sqrt{m_2(p)}W_2(q,q').
\]
Apply this twice, coupling the two independent noises on the common base space. Since $\|Z\|_2\le R$,
\begin{equation}\label{BF-eq:functionalperturb}
 \sup_{Z\in\mathsf K_{R,m}}|F_{\nu_1,q_1}(Z)-F_{\nu_0,q_0}(Z)|\le\Delta.
\end{equation}
For a strongly convex function minimized on a convex set, comparison along the segment from its minimizer gives
\[
 V_0(Z_1)-V_0(Z_0)\ge\frac\kappa2D^2,\qquad
 V_1(Z_0)-V_1(Z_1)\ge\frac\kappa2D^2,
 \quad D=\|Z_1-Z_0\|_2.
\]
Adding and using \eqref{BF-eq:functionalperturb} and Cauchy--Schwarz gives $\kappa D^2\le2\Delta+AD$. Solving this quadratic inequality proves \eqref{BF-eq:jointstability}.
\end{proof}

\begin{corollary}[Variation of both endpoint marginals]\label{BF-cor:jointendpoints}
Let $(\mu_i,\nu_i)$ have Gaussian Bass minimizers whose latent maps are bounded by $R$ and normalized to the same mean. If their Bass measures are $\alpha_i$, then
\[
 W_2(\alpha_0,\alpha_1)
 \le\frac{A+\sqrt{A^2+8\kappa(R+\sqrt d)W_2(\nu_0,\nu_1)}}{2\kappa},
 \qquad A=W_2(\mu_0,\mu_1),
\]
where $\kappa$ is a common bounded-slice modulus for the two targets. For a fixed target this reduces to
\begin{equation}\label{BF-eq:bassstability}
 W_2(\alpha_0,\alpha_1)\le\kappa^{-1}W_2(\mu_0,\mu_1).
\end{equation}
More precisely, on every coupling of $X_0,X_1$, the normalized latent maps satisfy $\|Z_1-Z_0\|_2\le\kappa^{-1}\|X_1-X_0\|_2$ when $\nu_0=\nu_1$.
\end{corollary}
\begin{proof}
Realize the normalized latent maps on an optimal coupling of the initial laws. They remain minimizers after enlarging the base sigma-field, since their gradient equations are pointwise functions of the respective latent variables. Apply Theorem~\ref{BF-thm:perturbation} with $q_0=q_1=\gamma_d$. The last assertion follows by the same argument on any prescribed coupling.
\end{proof}

The common latent bound is an assumption in Corollary~\ref{BF-cor:jointendpoints}. It can fail as an initial support approaches the boundary of the terminal convex hull. Figure~\ref{BF-fig:boundary} gives the exact dependence in a two-point model.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{Bass-flow-boundary.pdf}
\caption{For $X=aS$, $Z=zS$ with a symmetric sign $S$, and terminal law $(\delta_{-1}+\delta_1)/2$, the normalized Bass functional is $V_a(z)=2\varphi(z)+z(2\Phi(z)-1)-az$. Its minimum is $z^*_a=\Phi^{-1}((1+a)/2)$ and its second derivative there is $2\varphi(z^*_a)$. As $a\uparrow1$, the latent minimizer diverges and its local curvature tends to zero. The curves are evaluations of these exact formulas.}\label{BF-fig:boundary}
\end{figure}
\section{Complete couplings and martingale paths}\label{BF-sec:algorithms}
Throughout this section the reference is Gaussian, and $V=V_{\gamma_d}$.
Assume for the complete-coupling estimates that
\begin{equation}\label{BF-eq:uniformlc}
 \nu(dy)=c_Ve^{-V_\nu(y)}\,dy,\qquad
 V_\nu(y)-\frac{|y|^2}{2L^2}\ \text{is convex},\quad L>0.
\end{equation}
The convex potential may take the value $+\infty$ outside a convex support. This additional curvature hypothesis is used in the next comparison.

\begin{lemma}[Common-noise comparison of the optimal maps]\label{BF-lem:mapsmooth}
For $Z_0,Z_1\in L^2$ on the same base space, set
\[
 W_i=Z_i+G,\qquad Y_i=T_{Z_i}(W_i),
\]
using the same independent Gaussian. Under \eqref{BF-eq:uniformlc},
\begin{equation}\label{BF-eq:mapcocoercive}
 \E[(Z_1-Z_0)\cdot(Y_1-Y_0)]\ge L^{-1}\E|Y_1-Y_0|^2.
\end{equation}
Consequently
\begin{equation}\label{BF-eq:maplip}
 \|Y_1-Y_0\|_2\le L\|Z_1-Z_0\|_2,\qquad
 \|DV(Z_1)-DV(Z_0)\|_2\le L\|Z_1-Z_0\|_2.
\end{equation}
The gradient is also $L^{-1}$-cocoercive.
\end{lemma}
\begin{proof}
If $\rho$ is the density of $Z_i+G$, differentiation of the Gaussian convolution gives
\[
 D^2(-\log\rho)(w)=I_d-\Cov(Z_i\mid Z_i+G=w)\preceq I_d.
\]
The upper-source and lower-target form of Caffarelli's contraction theorem therefore gives $\Lip(T_{Z_i})\le L$; see \cite{Caffarelli} and \cite[Theorem~2.2]{Kolesnikov}. For extended target potentials, apply this first to the Moreau regularizations of the convex function $V_\nu-|\cdot|^2/(2L^2)$. These retain the same lower quadratic curvature and a common affine lower bound. After normalization their densities converge in $W_2$ by Gaussian domination. Stability of optimal plans and compactness of the $L$-Lipschitz maps pass the bound to the limiting target.

Write $T_{Z_i}=\nabla v_i$. The conjugates $v_i^*$ are $1/L$-strongly convex. Fenchel equality and strong convexity imply
\begin{align*}
 v_0^*(Y_1)&\ge v_0^*(Y_0)+W_0\cdot(Y_1-Y_0)+\frac1{2L}|Y_1-Y_0|^2,\\
 v_1^*(Y_0)&\ge v_1^*(Y_1)+W_1\cdot(Y_0-Y_1)+\frac1{2L}|Y_1-Y_0|^2.
\end{align*}
These inequalities can be integrated without subtracting infinite quantities. Each $v_i$ has at most quadratic growth because its gradient is $L$-Lipschitz; $W_i,Y_i\in L^2$ and
$v_i^*(Y_i)=W_i\cdot Y_i-v_i(W_i)$ show that $v_i^*\in L^1(\nu)$. The two terminal variables have this same law, so both conjugate differences cancel in expectation. Adding gives
\[
 L^{-1}\E|Y_1-Y_0|^2\le\E[(W_1-W_0)\cdot(Y_1-Y_0)].
\]
The Gaussian cancels from $W_1-W_0$, proving \eqref{BF-eq:mapcocoercive}. Cauchy--Schwarz proves the map estimate. Conditional expectation proves the gradient estimate and
\begin{equation}\label{BF-eq:gradientcocoercive}
 \langle DV(Z_1)-DV(Z_0),Z_1-Z_0\rangle
 \ge L^{-1}\|DV(Z_1)-DV(Z_0)\|_2^2.
\end{equation}
\end{proof}

\begin{corollary}[Projected gradient iteration]\label{BF-cor:projected}
Decrease $\kappa$ if necessary so that $0<\kappa\le L$. On $\mathsf K_{R,m}$, the iteration
\[
 Z_{n+1}=\operatorname{Proj}_{\mathsf K_{R,m}}\bigl(Z_n-L^{-1}DV(Z_n)\bigr)
\]
satisfies
\begin{equation}\label{BF-eq:projectedrate}
 \|Z_n-Z^*\|_2\le(1-\kappa/L)^{n/2}\|Z_0-Z^*\|_2.
\end{equation}
\end{corollary}
\begin{proof}
Combine \eqref{BF-eq:gradientcocoercive} with strong monotonicity to obtain
\[
 \|(Z_1-Z_0)-L^{-1}(DV(Z_1)-DV(Z_0))\|_2^2
 \le(1-\kappa/L)\|Z_1-Z_0\|_2^2.
\]
Projection is nonexpansive and $Z^*$ is fixed by the iteration.
\end{proof}

\begin{theorem}[Exponential convergence of the reference coupling]\label{BF-thm:couplingrate}
Under Theorem~\ref{BF-thm:flow} with $q=\gamma_d$ and \eqref{BF-eq:uniformlc}, let $Z_t$ be the Gaussian Bass flow and realize
\[
 Y_t=T_{Z_t}(Z_t+G),\qquad Y^*=T_{Z^*}(Z^*+G)
\]
using a single Gaussian independent of $X$. Every $Y_t$ has law $\nu$, $\E[Y^*\mid X]=X$, and
\begin{align}\label{BF-eq:couplingrate}
 \|Y_t-Y^*\|_2&\le Le^{-\kappa t}\|Z_0-Z^*\|_2,\\
 \|\E[Y_t\mid X]-X\|_2&\le Le^{-\kappa t}\|Z_0-Z^*\|_2.\notag
\end{align}
Thus the complete couplings $(X,Y_t)$ converge in $W_2$ at the first rate, with both endpoint marginals exact for every $t$. The proximal and projected iterations satisfy the corresponding estimates with their geometric factors. For an unbounded square-integrable start, replace the exponential latent bound by \eqref{BF-eq:tailrate} or the corresponding proximal bound.
\end{theorem}
\begin{proof}
The transport constraint gives the exact terminal law. Stationarity gives the limiting conditional mean. Lemma~\ref{BF-lem:mapsmooth} and \eqref{BF-eq:rates} give the first bound. For the second, use $\E[Y_t\mid X]-X=DV(Z_t)$ and the Lipschitz gradient estimate relative to $Z^*$. The common-space coupling of the two pairs has zero error in its first coordinate, yielding the stated $W_2$ bound.
\end{proof}

\begin{corollary}[Stability of the optimal martingale coupling]\label{BF-cor:martingalestability}
Under the fixed-target assumptions of Corollary~\ref{BF-cor:jointendpoints} and \eqref{BF-eq:uniformlc}, let $\pi_i^*$ be the canonical optimal martingale couplings of $(\mu_i,\nu)$. In the product Euclidean metric,
\[
 W_2(\pi_0^*,\pi_1^*)\le\sqrt{1+L^2/\kappa^2}\,W_2(\mu_0,\mu_1).
\]
\end{corollary}
\begin{proof}
Use an optimal coupling of $X_0,X_1$ and a common independent Gaussian for their normalized latent maps. Corollary~\ref{BF-cor:jointendpoints} controls the latent difference, and Lemma~\ref{BF-lem:mapsmooth} controls the terminal difference. Add the two squared errors. The resulting martingale couplings have bounded latent laws and second-moment terminal laws, so the integrability criterion of \cite[Proposition~2.2]{BHP} identifies them as the unique maximal-covariance optimizers.
\end{proof}

\subsection{Convergence of the complete martingale path}
\label{BF-sec:pathconvergence}
The common-noise map estimate also controls the entire martingale
and its diffusion coefficient. Let $(B_s)_{0\le s\le1}$ be standard
Brownian motion independent of $X$. For every $Z\in L^2(\sigma(X))$
define
\[
 Y^Z=T_Z(Z+B_1),\qquad
 M_s^Z=\E[Y^Z\mid\sigma(X,B_r:0\le r\le s)]
      =(\nabla v_Z*\gamma_{1-s})(Z+B_s).
\]
The process $M^Z$ is a square-integrable martingale. Its terminal law
is exactly $\nu$, and its initial value is $X+DV(Z)$.

\begin{theorem}[Path and diffusion-coefficient bounds]
\label{BF-thm:pathrate}
Assume the terminal curvature condition \eqref{BF-eq:uniformlc}.
For $Z_0,Z_1$ on the same base space, construct $M^{Z_0},M^{Z_1}$
using the same Brownian motion. Then
\begin{align}\label{BF-eq:pathbound}
 \left(\E\sup_{0\le s\le1}|M_s^{Z_1}-M_s^{Z_0}|^2\right)^{1/2}
   &\le2L\|Z_1-Z_0\|_2,\\
 \E\int_0^1\|\sigma_s^{Z_1}-\sigma_s^{Z_0}\|_{\rm HS}^2\,ds
   &\le L^2\|Z_1-Z_0\|_2^2,\label{BF-eq:diffusionbound}
\end{align}
where $dM_s^Z=\sigma_s^Z\,dB_s$.
Consequently every latent convergence estimate proved in this paper
for the Gaussian reference gives the same rate in $W_2$ on continuous paths with the uniform
metric, and in $L^2$ for the diffusion coefficients. At the stationary
minimizer of $V=V_{\gamma_d}$, the limiting process has initial law $\mu$ and is the
optimal Bass martingale.
\end{theorem}
\begin{proof}
The difference of the two processes is the conditional expectation
of $Y^{Z_1}-Y^{Z_0}$. Doob's $L^2$ inequality and
\eqref{BF-eq:maplip} give \eqref{BF-eq:pathbound}. The heat
representation gives continuous versions and a Brownian martingale
representation. Equivalently, for $s<1$,
$\sigma_s^Z=D^2(v_Z*\gamma_{1-s})(Z+B_s)$; the terminal limit is
understood in $L^2$. It\^o isometry gives the exact identity
\[
 \E\int_0^1\|\sigma_s^{Z_1}-\sigma_s^{Z_0}\|_{\rm HS}^2\,ds
 =\E|Y^{Z_1}-Y^{Z_0}|^2
  -\E|M_0^{Z_1}-M_0^{Z_0}|^2.
\]
The right-hand side is at most
$L^2\|Z_1-Z_0\|_2^2$. The joint construction is an admissible
coupling of the path laws, which proves the Wasserstein assertion.
At a stationary bounded minimizer, $M_0=X$ and the integrable
optimality certificate identifies the process as the optimal Bass
martingale. Before stationarity, the exact initial value is
$X+DV(Z)$ as stated above.
\end{proof}

\subsection{The natural filtration and adapted stability}
The common Brownian construction controls the information available along
the path.  The filtration argument underlying this assertion is already
present in the Brownian martingale Benamou--Brenier theory
\cite[Lemma~6.3]{BBHK}; see also \cite[Section~7.2]{AcciaioMarini2026}
for additive reference processes.  We record its precise form because it
turns the quantitative estimates above into adapted estimates.

Write $P_t v=v*\gamma_t$, and let
$I=\operatorname{int}\overline{\operatorname{conv}}(\operatorname{supp}\nu)$.
For a full-span target satisfying \eqref{BF-eq:uniformlc}, this is a
nonempty open convex set.  For $Z\in L^2$, let $v_Z$ be a convex potential
whose gradient transports $\mathcal L(Z)*\gamma_d$ to $\nu$.

\begin{lemma}[Heat coordinates and the natural filtration]
\label{BF-lem:heatcoordinates}
For every $0\le s<1$, the map
\[
 f_s^Z=\nabla P_{1-s}v_Z:\mathbb R^d\longrightarrow I
\]
is a smooth diffeomorphism, and
\[
 0\prec Df_s^Z(w)\preceq LI_d \qquad(w\in\mathbb R^d).
\]
The inverse is jointly smooth in $(s,y)\in[0,1)\times I$, with one-sided
smoothness at $s=0$.  If $B$ is independent of $Z$, then the completed
natural filtration of $M_s^Z=f_s^Z(Z+B_s)$ satisfies
\[
 \mathcal F_s^{M^Z}
   =\sigma(Z,B_r:0\le r\le s),\qquad 0\le s\le1,
\]
after the usual augmentation.  In particular, this assertion concerns
the latent variable $Z$ and does not assert recovery of any additional
initial variable from which $Z$ was constructed.
\end{lemma}
\begin{proof}
The contraction theorem gives $\operatorname{Lip}(\nabla v_Z)\le L$.
Thus $v_Z$ is finite on $\mathbb R^d$, has at most quadratic growth,
and its distributional Hessian is a bounded positive semidefinite
matrix-valued density.  Gaussian convolution is smooth.  If, for a
nonzero vector $e$, one had
$e^{\mathsf T}D^2P_t v_Z(w)e=0$ for some $t>0,w$, the positivity of the
Gaussian density would imply $\partial_{ee}v_Z=0$ almost everywhere.
The matrix Cauchy--Schwarz inequality then gives
$\partial_{ie}v_Z=0$ for every $i$.  Hence $e\cdot\nabla v_Z$ is
constant.  Its image law $\nu$ would be supported on a hyperplane,
contrary to full affine span.  This proves strict positive definiteness;
the upper bound follows by convolution.

Put $u=P_t v_Z$.  Jensen's inequality and the $L$-Lipschitz gradient give
\[
 0\le u(w)-v_Z(w)\le \frac{Ld t}{2}.
\]
Consequently $\operatorname{dom}u^*=\operatorname{dom}v_Z^*$.
The source law has an everywhere positive density, and $\nabla v_Z$ is
continuous, so
$\operatorname{supp}\nu=\overline{\nabla v_Z(\mathbb R^d)}$.
The usual range identity for a finite convex function gives
\[
 \overline{\operatorname{dom}v_Z^*}
  =\overline{\operatorname{conv}}(\operatorname{supp}\nu).
\]
For $y\in I=\operatorname{int}\operatorname{dom}u^*$, choose
$\varepsilon>0$ with $y+\varepsilon\overline B\subset
\operatorname{int}\operatorname{dom}u^*$.  Convexity makes $u^*$ bounded
above on this compact ball, so $u(w)-y\cdot w\ge\varepsilon|w|-C$.
It therefore has a minimizer.  Strict convexity makes that minimizer
unique, and its first-order equation is $\nabla u(w)=y$.  Conversely,
the positive Hessian makes the image of $\nabla u$ open, and Fenchel
equality puts it in $\operatorname{dom}u^*$, so the image lies in $I$.
The inverse function theorem proves the claimed diffeomorphism and
joint smoothness.

For $s<1$ the identities
\[
 Z=(f_0^Z)^{-1}(M_0^Z),\qquad
 B_s=(f_s^Z)^{-1}(M_s^Z)-Z
\]
give both inclusions of the natural filtrations.  Continuity gives
$B_1=\lim_{s\uparrow1}B_s$.  The usual augmentation preserves these
equalities because the Brownian filtration enlarged by an independent
initial variable is right-continuous after completion.
\end{proof}

\begin{corollary}[Transition kernels in heat coordinates]
\label{BF-cor:transitiondensity}
The process $M^Z$ is a Markov diffusion on $I$ before time one.  Its
diffusion coefficient is
\[
 a_s(y)=D^2P_{1-s}v_Z\big((f_s^Z)^{-1}(y)\big),
 \qquad 0\prec a_s(y)\preceq LI_d,
\]
and it is locally uniformly elliptic on compact subsets of
$[0,1)\times I$.  For $0\le s<t<1$, the transition density is
\[
 p_{s,t}(x,y)=
 \frac{\varphi_{t-s}\big((f_t^Z)^{-1}(y)-(f_s^Z)^{-1}(x)\big)}
 {\det Df_t^Z\big((f_t^Z)^{-1}(y)\big)},\qquad x,y\in I,
\]
where $\varphi_r$ is the density of $N(0,rI_d)$.  In particular, it is
smooth and strictly positive.  The exact intertwining identity is
\[
 P^M_{s,t}g\big(f_s^Z(w)\big)=P_{t-s}(g\circ f_t^Z)(w).
\]
\end{corollary}
\begin{proof}
The inverse heat coordinates identify the transition with the Brownian
increment $B_t-B_s$.  Change variables by $f_t^Z$ to obtain the density.
The backward heat equation for $f_s^Z$ cancels the drift in It\^o's
formula.  Continuity and positive definiteness give local uniform
ellipticity.
\end{proof}

For two path laws $P_0,P_1$ on $C([0,1];\mathbb R^d)$, write
$\Pi_{\rm bc}(P_0,P_1)$ for the couplings that are causal in both
directions for the completed natural filtrations.  We use two explicitly
specified costs:
\begin{align*}
 d_{{\rm bc},\infty}(P_0,P_1)^2
  &=\inf_{\Gamma\in\Pi_{\rm bc}(P_0,P_1)}
       \mathbb E_\Gamma\sup_{s\le1}|M_s^1-M_s^0|^2,\\
 d_{{\rm bc},[\cdot]}(P_0,P_1)^2
  &=\inf_{\Gamma\in\Pi_{\rm bc}(P_0,P_1)}
       \mathbb E_\Gamma\big[|M_0^1-M_0^0|^2
              +\operatorname{tr}[M^1-M^0]_1\big].
\end{align*}
The second is the martingale quadratic-variation adapted cost with the
initial discrepancy included.  Specifying that term matters when the
initial laws vary.  These definitions also distinguish the uniform-path
cost from the semimartingale adapted Wasserstein distance of
\cite{BBBE2020}.

\begin{theorem}[Adapted stability of Bass paths]
\label{BF-thm:adaptedpaths}
Assume \eqref{BF-eq:uniformlc}.  For any jointly distributed
$Z_0,Z_1\in L^2$, use a Brownian motion independent of the pair to
construct the two Bass paths, with common terminal law $\nu$.
Their joint law is bicausal, and
\begin{align*}
 d_{{\rm bc},\infty}(\mathcal L(M^{Z_0}),\mathcal L(M^{Z_1}))
   &\le 2L\|Z_1-Z_0\|_2,\\
 d_{{\rm bc},[\cdot]}(\mathcal L(M^{Z_0}),\mathcal L(M^{Z_1}))
   &\le L\|Z_1-Z_0\|_2.
\end{align*}
For normalized optimal latent variables under the fixed-target
assumptions of Corollary~\ref{BF-cor:jointendpoints},
\begin{align*}
 d_{{\rm bc},\infty}(P_0^*,P_1^*)&\le
       \frac{2L}{\kappa}W_2(\mu_0,\mu_1),\\
 d_{{\rm bc},[\cdot]}(P_0^*,P_1^*)&\le
       \frac{L}{\kappa}W_2(\mu_0,\mu_1).
\end{align*}
Every latent convergence rate above therefore holds for both adapted
path costs, including the rates from unbounded $L^2$ initializations.
\end{theorem}
\begin{proof}
Lemma~\ref{BF-lem:heatcoordinates} identifies the individual past
sigma-fields as $\sigma(Z_i,B_r:r\le s)$.  Given the complete first path,
the second past depends only on the first past and on the conditional
law of $Z_1$ given $Z_0$: the future Brownian increments are independent
of $(Z_0,Z_1)$ and the Brownian past.  This proves causality.  Interchange
the indices for reverse causality.  Equivalently, conditional on the
joint past, the future of either coordinate has its own conditional
law given its individual past.

Theorem~\ref{BF-thm:pathrate} gives the uniform-path bound.  The exact
martingale isometry gives
\[
 \mathbb E|M_0^{Z_1}-M_0^{Z_0}|^2
 +\mathbb E\operatorname{tr}[M^{Z_1}-M^{Z_0}]_1
 =\mathbb E|Y^{Z_1}-Y^{Z_0}|^2
 \le L^2\|Z_1-Z_0\|_2^2.
\]
This proves the second bound.  Use an optimal coupling of the initial
laws and the every-coupling latent estimate in
Corollary~\ref{BF-cor:jointendpoints} to obtain the last two estimates.
\end{proof}

\begin{corollary}[Conditional-kernel stability]
\label{BF-cor:adaptedkernels}
For a joint law $\pi(dx,dy)=\mu(dx)\pi_x(dy)$ define
\[
 AW_2(\pi_0,\pi_1)^2
 =\inf_{\chi\in\Pi(\mu_0,\mu_1)}
   \int\big(|x_0-x_1|^2+W_2^2(\pi_{0,x_0},\pi_{1,x_1})\big)
       \,\chi(dx_0,dx_1).
\]
Under the preceding fixed-target hypotheses,
\[
 AW_2(\pi_0^*,\pi_1^*)
    \le\sqrt{1+L^2/\kappa^2}\,W_2(\mu_0,\mu_1).
\]
For fixed $X$ and arbitrary $Z_i\in L^2(\sigma(X))$, let
$\pi_i=\mathcal L(X,T_{Z_i}(Z_i+G))$.  Then
\[
 AW_2(\pi_0,\pi_1)\le L\|Z_1-Z_0\|_2.
\]
The last statement does not require the intermediate couplings to be
martingales.
\end{corollary}
\begin{proof}
On any coupling of $X_0,X_1$, a common independent $G$ couples the
conditional terminal kernels.  Its marginal conditional on $(X_0,X_1)$
depends only on the corresponding $X_i$, so this is an admissible
two-time bicausal coupling.  Apply \eqref{BF-eq:maplip}, add the squared
initial discrepancy, and then minimize over the initial coupling.
For the last statement couple the identical initial variables.
\end{proof}

\begin{corollary}[Optimal-stopping errors]
\label{BF-cor:stopping}
Let $R(t,\omega)$ be a Borel nonanticipative reward on continuous paths,
and suppose
\[
 |R(t,\omega)-R(t,\widetilde\omega)|
 \le K\sup_{r\le t}|\omega_r-\widetilde\omega_r|,
 \qquad \sup_{t\le1}|R(t,0)|<\infty.
\]
Define $\mathcal S_R(P)=\sup_\tau\mathbb E_P R(\tau,M)$, where the
supremum is over stopping times of the completed natural filtration.
For the Bass laws above,
\[
 |\mathcal S_R(\mathcal L(M^{Z_1}))
   -\mathcal S_R(\mathcal L(M^{Z_0}))|
 \le 2KL\|Z_1-Z_0\|_2.
\]
For the optimal endpoint pairs this is at most
$2KL\kappa^{-1}W_2(\mu_0,\mu_1)$.  No continuity in the stopping-time
variable is needed for this comparison.
\end{corollary}
\begin{proof}
Use the common-Brownian coupling.  By the filtration identity, any
stopping time of the first path is a measurable stopping rule in
$(Z_0,B)$.  Conditional on $Z_1$, the extra variable $Z_0$ can be realized
as a Borel function of $Z_1$ and a uniform random variable independent
of $(Z_1,B)$.  Thus that rule is a randomized stopping time for the
second path.  Freezing the independent randomization gives an ordinary
stopping time for almost every seed; averaging cannot exceed the
supremum over ordinary stopping times.  Consequently
\[
 \mathbb E R(\tau,M^{Z_0})
 \le\mathcal S_R(\mathcal L(M^{Z_1}))
       +K\mathbb E\sup_{s\le1}|M_s^{Z_0}-M_s^{Z_1}|.
\]
The hypotheses and square integrability make every expectation finite.
Take the supremum, exchange the two indices, and apply the uniform-path
bound.  The same argument on an optimal initial coupling proves the
endpoint estimate.
\end{proof}

\begin{corollary}[A whole signing law with exponentially calibrated reference]\label{BF-cor:signs}
Let a finite signing law satisfy
\[
 S=(A\sigma,\sigma)\preceq_{\mathrm{cx}}N(0,\Gamma),\qquad \Gamma\succ0.
\]
For every $c>1$, its law can be coupled through the above flow to references $R_t$ and $R^*$ such that
\[
 R_t\sim R^*\sim N(0,c^2\Gamma),\qquad
 \E[R^*\mid\sigma]=S,
\]
and, for constants $C,\kappa>0$ depending on this fixed problem,
\[
 \E\big|\Gamma^{-1/2}(R_t-R^*)\big|^2
 +\E\big|\Gamma^{-1/2}(\E[R_t\mid\sigma]-S)\big|^2
 \le Ce^{-2\kappa t}.
\]
The complete signing distribution and the complete Gaussian reference marginal are exact at every stage. Block independence in the Gaussian marginal is retained when $\Gamma$ is block diagonal. The same exponential rate holds for the complete martingale path in the uniform $L^2$ metric and for its diffusion coefficient in $L^2$.
\end{corollary}
\begin{proof}
Whiten $S$ by $\Gamma^{-1/2}$. Its finite law is compactly supported. Corollary~\ref{BF-cor:inflation} gives irreducibility for the target $N(0,c^2I)$, and Theorem~\ref{BF-thm:couplingrate} applies with $L=c$. Theorem~\ref{BF-thm:pathrate} also gives complete-path and diffusion-coefficient convergence in the whitened coordinates. Return to the original coordinates. The sign vector is part of $S$, so conditioning on $S$ is equivalent to conditioning on $\sigma$.
\end{proof}

The rates count iterations of exact variational subproblems. Numerical cost also depends on the representation of the initial law and on how transport, projection or proximal subproblems are solved.

\end{document}